\documentclass[11pt]{amsart}
\usepackage{amssymb,amsmath,amsthm,mathtools,array,booktabs}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\Qb}{\overline{\mathbb{Q}}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Ga}{\mathbb{G}_{\mathrm a}}
\newcommand{\Gm}{\mathbb{G}_{\mathrm m}}
\newcommand{\Lg}{\mathcal{L}}
\newcommand{\Lt}{\widetilde{\mathcal{L}}}
\newcommand{\vp}{\varpi}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\rk}{\mathrm{rk}}
\newcommand{\wt}{\mathrm{wt}}
\newcommand{\Lie}{\mathrm{Lie}}
\newcommand{\Hom}{\mathrm{Hom}}
\newcommand{\yh}{\hat y}
\newcommand{\sL}{\mathsf L}
\newcommand{\file}[1]{{\def\_{\textunderscore\allowbreak}\texttt{#1}}}

\title[Period lines and elliptic logarithms]{Period lines and elliptic logarithms:\\ four exponentials at ratios of CM
periods, and the reach of Waldschmidt's method}
\author{Shawn Krisman}
\date{27 November 2026}

\usepackage{etoolbox}
\AtBeginEnvironment{abstract}{}
\begin{document}

\begin{abstract}
We give a criterion under which Waldschmidt's subgroup theorem with period term (1988), applied subgroup by subgroup on
a line of codimension two through a period vector of three columns of weight two, proves a four exponentials statement.
The criterion is a finite check on which coordinates of the group a subgroup can kill, together with bounds on a few
relation spaces that come from classical transcendence results. Once the criterion is in place, individual instances
are cheap. The most natural ones are these. Let $E_1,E_2,E_3$ be elliptic curves over $\Qb$ with complex
multiplication, with periods $\Omega_j$ such that $t=\Omega_2/\Omega_1$ and $t'=\Omega_3/\Omega_1$ are linearly
independent over $\Q$. Then for every nonzero logarithm $\lambda$ of an algebraic number and every nonzero elliptic
logarithm $u$ of an algebraic point of $E_1$, the numbers $e^{\lambda t},e^{\lambda t'},e^{ut},e^{ut'}$ are not all
algebraic. If the CM fields are distinct, the same holds for $e^{tu_1},e^{t'u_1},e^{tu_2},e^{t'u_2}$, with $u_j$ an
elliptic logarithm of a non-torsion algebraic point of $E_j$. The ratios $t,t'$ have period weight $0$. For all pairs of data, four
exponentials was previously known at transcendental CM-period exponents only in classes of weight $\pm1$ and $\pm2$ (the
latter being $\Qb^\times\pi^{\pm1}$), unless an unexpected period relation holds; at weight $0$ only some particular
pairs had been treated, with both rows on a single curve. The statements above are also for particular pairs, with
rows given by logarithms of algebraic numbers or on different curves. We also show where the method stops. Within an explicit model, the hyperplane count reaches only the
classes treated earlier, $\Qb^\times\pi^{\pm1}$, and their M\"obius images. On codimension-two lines through one period vector, a strict count from
two data that is not already given by a projection forces three columns of weight two, which is exactly the setting of
the criterion. Finally we record how complex conjugation splits the complex-exponent instances $2^\sigma,3^\sigma\in O_K$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection*{The conjecture and what was known at periods}
Let $\Qb$ be the algebraic closure of $\Q$ in $\C$ and $\Lg=\{z\in\C:e^z\in\Qb^\times\}$. The \emph{four exponentials
conjecture} says: if $x_1,x_2\in\C$ are linearly independent over $\Q$ and so are $y_1,y_2$, then the four numbers
$e^{x_iy_j}$ are not all algebraic \cite{W22}. With $x=(\log\alpha,\log\beta)$ and $y=(1,t)$ it says that $\alpha^t$,
$\beta^t$ are not both algebraic when $t\notin\Q$. It is known for algebraic $t$ (Gel'fond--Schneider), for $t\in\Qb^\times
\pi^{\pm1}$ (from Roy's strong six exponentials theorem \cite{Roy92}), and open in general. The six exponentials theorem
(Lang, Ramachandra; \cite[Ch.~II]{La66}) proves the analogous statement with three numbers $y_j$.

At periods, the earlier paper \cite{Note} proved the conjecture, and its strong form, at
\[
t\in\Qb^\times P^{\pm1}\ \cup\ \Qb^\times(P/\pi)^{\pm1}
\]
for every nonzero eigen-period $P$ of a CM abelian variety over $\Qb$ (for a CM elliptic curve: $t\in\Qb^\times\Omega^{\pm1}$
or $\Qb^\times(\Omega/\pi)^{\pm1}$), by explicit applications of Waldschmidt's subgroup theorem with period term
\cite[Thm.~4.1]{W88} in its hyperplane case. Those results hold for all pairs $x$; for particular pairs,
\cite[\S7]{BetaPaper} also reaches ratios $\Omega'/\Omega$ of periods of two CM curves, with both rows on a single curve. This paper asks what else that theorem can prove for four exponentials at
periods, and where it stops. The answer has three parts: one mechanism (codimension-two lines through a period vector,
Theorem~\ref{thm:schema}); its natural instances, at \emph{ratios} of periods of CM curves (Theorems~\ref{thm:T94p}
and~\ref{thm:T101}); and counting lemmas which show that this mechanism is the only room the method leaves
(Theorem~\ref{thm:limits}). We stress that once the mechanism is known, instances are cheap: each is a finite check plus
two or three classical transcendence inputs. The contribution is the mechanism and its boundary.

\subsection*{Notation}
For an elliptic curve $E$ over $\Qb$ with Weierstrass function $\wp_E$ and period lattice $\Lambda_E$ we put
$\Lg_E=\Lambda_E\cup\{u\in\C:\wp_E(u)\in\Qb\}$, the elliptic logarithms of the algebraic points of $E$. If $E$ has complex
multiplication by an order in the imaginary quadratic field $k$ and $\Omega\ne0$ is a period, then $\Q\Lambda_E=k\Omega$,
and $u\in\Lg_E$ is the logarithm of a torsion point iff $u\in k\Omega$. CM elliptic curves over $\Qb$ are isogenous iff their
CM fields are equal. For curves given as $y^2=x^3+ax+b$ we use $z\mapsto(\wp(z),\wp'(z)/2)$ with $g_2=-4a$, $g_3=-4b$.

\subsection*{The mechanism}
Theorem~\ref{thm:schema} in \S\ref{sec:schema} is stated for \emph{period-line configurations}: three columns, each made of
two of the groups $\Gm$, $E_c$ (CM curves with distinct CM fields), possibly with a third group $\Ga$, a nonzero period
$P_j$ of one of the groups $\Gm$, $E_c$ of column $j$, and two numbers $x_1,x_2$ such that each entry $x_iP_j$ is assigned to one group of column $j$ and is a
logarithm of an algebraic point of it. The theorem says that such a configuration
cannot be algebraic as soon as a combinatorial inequality,
\[
2\,r(\sL)+2\,w(\sL)<1+5\dim U(\sL),
\]
holds for every ``layout'' $\sL$ of a possible algebraic subgroup; here $w$ counts weight, $U$ is the image of the
subgroup in $\C^3$, and $r$ is the dimension of an intersection of \emph{relation spaces} $R_s\subset F_s^2$ ($F_s=\Q$, $k_c$ or $K$ for $\Gm$, a curve $E_c$ or
$\Ga$), which record which combinations of the entries in a slot $s$ are periods (zero for $\Ga$). Only the $R_s$ involve the numbers.

\subsection*{The headline instances}

\begin{theorem}\label{thm:T94p}
Let $E_1,E_2,E_3$ be elliptic curves over $\Qb$ with complex multiplication, and let $\Omega_j\ne0$ be a period of $E_j$.
Put $t=\Omega_2/\Omega_1$, $t'=\Omega_3/\Omega_1$ and assume that $t,t'$ are linearly independent over $\Q$. Then for
every $\lambda\in\Lg\setminus\{0\}$ and every $u\in\Lg_{E_1}\setminus\{0\}$ the four numbers
\[
e^{\lambda t},\qquad e^{\lambda t'},\qquad e^{ut},\qquad e^{ut'}
\]
are not all algebraic.
\end{theorem}

Here $\lambda,u$ are $\Q$-linearly independent (by Lemma~\ref{lem:inputs}(a) if $u$ is not torsion; if $u\in k_1\Omega_1$,
then $\lambda\in\Q u$ would give $\lambda\in\Lg\cap\Qb\Lg_{E_1}$, contrary to (W) of \S\ref{sec:inputs}). So
Theorem~\ref{thm:T94p} is exactly the four exponentials conjecture for $x=(\lambda,u)$, $y=(t,t')$. Most of its cases
follow from Gel'fond--Schneider and W\"ustholz's theorem (\S\ref{sec:T94p}). The substance is:

\begin{theorem}\label{thm:T94}
In Theorem~\ref{thm:T94p} assume that the CM fields $k_1,k_2,k_3$ are pairwise distinct and that $u\notin k_1\Omega_1$.
Write $\lambda=\log\alpha$ with $\alpha\in\Qb^\times$. Then $\alpha^{t}=e^{t\log\alpha}$, $\alpha^{t'}$, $e^{ut}$, $e^{ut'}$ are
not all algebraic.
\end{theorem}

\begin{example}\label{ex:T94}
Let $E_1\colon y^2=x^3-2x$ ($j=1728$, CM by $\Q(i)$) with the point $(2,2)$, $E_2\colon y^2=x^3+2$ ($j=0$, CM by
$\Q(\sqrt{-3})$) and $E_3\colon y^2=x^3-30x+56$ ($j=8000$, CM by $\Q(\sqrt{-2})$). The point $(2,2)$ has infinite order:
twice it is $(9/4,-21/8)$, which is not integral (Nagell--Lutz). So if $u$ is an elliptic logarithm of $(2,2)$ and
$\Omega_j$ are nonzero periods, then $2^{\Omega_2/\Omega_1}$, $2^{\Omega_3/\Omega_1}$, $e^{u\Omega_2/\Omega_1}$,
$e^{u\Omega_3/\Omega_1}$ are not all algebraic. (Checked in exact arithmetic: \file{anc/check\_examples.py}.)
\end{example}

\begin{theorem}[two elliptic rows]\label{thm:T101}
Let $E_1,E_2,E_3$, $k_j$, $\Omega_j$, $t$, $t'$ be as in Theorem~\ref{thm:T94}. For $u_1\in\Lg_{E_1}\setminus k_1\Omega_1$ and
$u_2\in\Lg_{E_2}\setminus k_2\Omega_2$, the numbers $e^{tu_1}$, $e^{t'u_1}$, $e^{tu_2}$, $e^{t'u_2}$ are not all algebraic.
\end{theorem}

Theorem~\ref{thm:T101} holds for every $u_1\in\Lg_{E_1}\setminus\{0\}$ and for arbitrary CM fields with $t,t'$
$\Q$-independent, provided $u_2$ is not torsion (Remark~\ref{rem:T101p}); the case of a torsion $u_2$ is open. Further
instances of the mechanism, among them a Weierstrass-entry variant of Theorem~\ref{thm:T94}, are listed in
\S\ref{sec:further}; \S\ref{sec:T101a} gives a two-number statement proved by the hyperplane case of the same theorem:
for CM curves with distinct CM fields, $e^{\beta\Omega_2/\Omega_1}$ and $e^{u\Omega_2/\Omega_1}$ are not both algebraic
when $\beta\in\Qb^\times$ and $u\in\Lg_{E_1}\setminus\{0\}$ (Theorem~\ref{thm:T101a}).

\subsection*{The limits of the method}

\begin{theorem}[summary of \S\ref{sec:limits}]\label{thm:limits}
\leavevmode
\begin{enumerate}
\item \emph{Hyperplane count.} An argument through the hyperplane case of \cite[Thm.~4.1]{W88} (or \cite[Th\'eor\`eme
(iii)]{RW93}) on products of $\Gm$, $\Ga$, CM elliptic curves, their universal vector extensions and CM eigen-coordinates,
using only period vectors whose coordinates are single monomial period classes, proves four exponentials at a
period-monomial exponent $s\notin\Qb$ only if $s$ or $1/s$ lies in $\Qb^\times P\cup\Qb^\times P/\pi\cup\Qb^\times\pi$ for an
eigen-period $P$ (Proposition~\ref{prop:paircost}). With the free M\"obius closure of the strong form
(Remark~\ref{rem:mobius}) these are exactly the classes of \cite{Note} and the classical class $\Qb^\times\pi^{\pm1}$. In
particular no exponent of period weight $0$, such as $\Omega_1/\Omega_2$, $\Omega_1\Omega_2/\pi$, $\Omega^2/\pi$ or a Beta value
divided by an elliptic period, is reached (Lemma~\ref{lem:weight}).
\item \emph{Codimension-two lines without period term.} On a line in $\C^3$ with $\kappa=0$ (the setting of
\cite[Thm.~P]{Note}), a contradiction from two data forces three columns of weight one; if each row has the maximal number
of free entries, the coordinate ratios of the line have nonzero period weight, and at a weight-$0$ ratio at least three
entries are not free (Lemma~\ref{lem:kappa0}).
\item \emph{Codimension-two lines with one period vector.} With $\kappa=1$, a contradiction from two data that is not
already given by a projection to $\C^2$ forces every column to have weight exactly two (Lemma~\ref{lem:kappa1}), which is
the setting of Theorem~\ref{thm:schema}; and in that setting the criterion of Theorem~\ref{thm:schema} is exactly what
the count gives when the data lost to a subgroup are bounded through its dead slots (Remark~\ref{rem:schema-boundary}). We do not treat $\kappa\ge2$.
\end{enumerate}
\end{theorem}

Item (i) is a proof sketch relative to the stated model; items (ii) and (iii) are proved within the slot model of
\S\ref{sec:codim2}. These are statements about one method, not about the numbers: Theorem~\ref{thm:T94} is predicted by
the four exponentials conjecture whatever the method.

\subsection*{Dependence on published theorems}
Theorems~\ref{thm:schema}, \ref{thm:T94}, \ref{thm:T101}, the instances of \S\ref{sec:further} and Theorem~\ref{thm:T101a}
(through the hyperplane case) are proved modulo Waldschmidt's Theorem~4.1 \cite[pp.~385--386]{W88}, quoted as Theorem~\ref{thm:W88}; the instances also use the
Schneider--Lang criterion \cite[Ch.~III, Thm.~1]{La66} and, where stated, W\"ustholz's theorem in the form (W), Gel'fond--Schneider (GS)
and Schneider's theorem (S) of \S\ref{sec:inputs}; Theorem~\ref{thm:T94p} follows from Theorem~\ref{thm:T94} with (W)
and (GS). Each application of Theorem~\ref{thm:W88} has $W\ne0$ and $\kappa>0$, a
case in which the printed proof indicates one step (the auxiliary function with multiplicities along $W$) by reference to
other papers; see \cite[\S2.1]{Note} for what this means and how far it has been checked. Each application satisfies the
condition (NR) of \S\ref{sec:W88}, and each group is of the form $\Ga^{d_0}\times\Gm^{d_1}\times E_1\times\dots\times E_m$;
for such groups Theorem~\ref{thm:W88} under (NR) is proved in Lean~4 \cite{LSG}, and so is a form of the Schneider--Lang
criterion. The instantiation (the groups, lifts and case checks below) is not formalised.

\subsection*{What is new, against the published papers}
As far as we found, Theorems~\ref{thm:schema}, \ref{thm:T94p}, \ref{thm:T101} and the instances of
\S\ref{sec:further} are not in print. We checked every statement of \cite{Note} and \cite{BetaPaper}:
\begin{itemize}
\item \cite[Thms.~A, S-A]{Note} cover $t\in\Qb^\times P^{\pm1}\cup\Qb^\times(P/\pi)^{\pm1}$. Theorem~\ref{thm:T94} is equivalent to
four exponentials at $y=(1,s)$, $s=\Omega_3/\Omega_2$, for the particular pair $x=(t\log\alpha,tu)$; $s$ has period weight $0$,
and lies in those classes only under a multiplicative relation between CM periods and $\pi$ that the Rohrlich--Lang
conjecture excludes (but which is not excluded unconditionally).
\item \cite[Thm.~P]{Note} is a codimension-two statement with $\kappa=0$, whose ratios have nonzero weight
(Lemma~\ref{lem:kappa0}).
\item The two-curve statements of \cite[\S7]{BetaPaper} (Theorem C42 and its corollary, e.g.\ $e^{\Omega_\rho u_1/\vp}$,
$e^{\Omega_\rho u_2/\vp}$ not both algebraic for $\Q(i)$-independent $u_1,u_2\in\Lg_{E_i}$) have both rows on one curve and one
period-ratio column; re-basing Theorem~\ref{thm:T94} at $E_2$ or $E_3$ puts both rows in $\Lg$, not in one $\Lg_E$.
\item \cite[Thm.~SE(1)]{BetaPaper} has slope $c\Omega'/\Omega$, data in $\Qb+\Qb\Lg_E$ and targets $\Qb+\Qb\Lg_E+\Qb\Lg_{E'}$;
Theorem~\ref{thm:T101a} is its sibling with targets in $\Lg$, and neither implies the other.
\item \cite[Thm.~CL4]{BetaPaper} (three CM curves) concerns lines through four period points and allows lines through the
origin, which is all that the data of Theorem~\ref{thm:T94} produce.
\end{itemize}
We also searched the arXiv, the Hexagon preprint server, GitHub and Zenodo with generic queries, and read Waldschmidt's
surveys \cite{W05,W06,W22,W04} and Bertolin--Waldschmidt \cite{BeW25}; keyword coverage of the arXiv is weak. The nearest
classical statements are the Lang--Ramachandra elliptic analogues of the six exponentials theorem \cite[\S3.2]{W06}, which
need more columns and use one function along each column. All our statements except Theorem~\ref{thm:T101c} (which has a Weierstrass entry) are special cases of the four
exponentials conjecture (of its strong form for Theorem~\ref{thm:T101a}); they are also predicted by the Grothendieck--Andr\'e
period conjecture for $1$-motives on $\Gm^s\times E_1\times E_2\times E_3$. Bertolin's elliptico-toric conjecture
\cite[\S1]{Be02} makes that period conjecture explicit for $1$-motives $[\Z^r\to\prod_jE_j\times\Gm^s]$ with pairwise
non-isogenous curves $E_j$, so our statements are conditional consequences of it (we have not written out the
translation); \cite[Conj.~3.21]{W04} is its special case without $\Gm$, and \cite[Conj.~4.1]{BeW25} is its form for a
single curve. Unconditionally, the results recalled in \cite[\S2]{BeW25} concern a single elliptic curve.

\subsection*{Conventions}
``Proved'' means proved here modulo the published theorems named in each proof. \emph{[Proof sketch]} marks arguments
complete only relative to a stated model or not written out in full; \emph{[Numerical]} marks computations that are
evidence, not proof; \emph{[Heuristic]} marks expectations. Computations that feed a statement are exact; scripts and their outputs are in
the folder \file{anc/} of the ancillary files, described at the end of the paper.

\subsection*{Organisation}
\S\ref{sec:tools} states the tools. \S\ref{sec:schema} proves the schema, \S\ref{sec:T94proof} Theorems~\ref{thm:T94}
and~\ref{thm:T94p}, and \S\ref{sec:companions} Theorem~\ref{thm:T101} and further instances. \S\ref{sec:limits} proves
Theorem~\ref{thm:limits}. \S\ref{sec:complex} treats complex exponents, and \S\ref{sec:remarks} collects controls, open
cases and numerics.

\section{Tools}\label{sec:tools}

\subsection{Waldschmidt's subgroup theorem}\label{sec:W88}

\begin{theorem}[{\cite[Thm.~4.1, pp.~385--386]{W88}}]\label{thm:W88}
Let $G=\Ga^{d_0}\times\Gm^{d_1}\times G_2$ be a connected commutative algebraic group over $\Qb$ of dimension
$d=d_0+d_1+d_2\ge1$, with projections $\pi_0,\pi_1$ onto the first two factors ($d_0,d_1$ need not be maximal). Let
$V\subset T_G(\C)$ be a subspace of dimension $N<d$, $W\subset V$ a subspace defined over $\Qb$, and $Y\subset V$ a
finitely generated subgroup with $\Gamma=\exp_GY\subset G(\Qb)$; put $\kappa=\rk_\Z(Y\cap\ker\exp_G)$. Then there is a
connected algebraic subgroup $G'\neq G$ defined over $\Qb$ such that, with $\delta=\dim G/G'$,
$\delta_0=\dim\Ga^{d_0}/\pi_0(G')$, $\delta_1=\dim\Gm^{d_1}/\pi_1(G')$, $\delta_2=\delta-\delta_0-\delta_1$,
$\lambda=\rk_\Z\,\Gamma/(\Gamma\cap G')$ and $\tau=\dim W/(W\cap T_{G'})$, one has $\delta>\tau$ and
\begin{equation}\label{eq:41}
(\lambda+\delta_1+2\delta_2)(d-N)\le(\delta-\tau)(d_1+2d_2-\kappa).
\end{equation}
\end{theorem}

We use it in the range
\[
2N\ge d_1+2d_0+\kappa,\tag{NR}\label{eq:NR}
\]
which is not a hypothesis of the theorem but the range in which its $W\ne0$ step has been checked outside print; for
$G=\Ga^{d_0}\times\Gm^{d_1}\times E_1\times\dots\times E_m$ with elliptic curves $E_j$ over $\Qb$, Theorem~\ref{thm:W88}
under (\ref{eq:NR}) is the Lean theorem \texttt{LSG.W88.theorem41Abelian} of \cite{LSG} (any $d_0$). Each proof below
checks (\ref{eq:NR}).

\begin{lemma}[$\lambda$ is computed on lifts]\label{lem:lift}
In Theorem~\ref{thm:W88}, let $\Omega(G)=\ker\exp_G$ and let $\Q Y$ be the $\Q$-span of $Y$. Then
$\lambda=\rk Y-\dim_\Q\bigl(\Q Y\cap(T_{G'}+\Q\Omega(G))\bigr)$ and $\kappa=\dim_\Q(\Q Y\cap\Q\Omega(G))$.
\end{lemma}

\begin{proof}
Since $G'$ is connected, $\exp_G(T_{G'})=G'$, so $\exp_G^{-1}(G')=T_{G'}+\Omega(G)$ and
$\Gamma\cap G'=\exp_G(Y\cap(T_{G'}+\Omega(G)))$. The kernel $Y\cap\Omega(G)$ of $\exp_G|_Y$ lies in $Y\cap(T_{G'}+\Omega(G))$,
so $\Gamma/(\Gamma\cap G')\cong Y/(Y\cap(T_{G'}+\Omega(G)))$. If $y\in\Q Y\cap(T_{G'}+\Q\Omega(G))$, then a positive multiple of
$y$ lies in $Y$ ($Y$ is finitely generated), and a further multiple lies in $Y\cap(T_{G'}+\Omega(G))$, because $T_{G'}$ is a
$\C$-space and every element of $\Q\Omega(G)$ has an integer multiple in $\Omega(G)$. Hence the $\Q$-span of
$Y\cap(T_{G'}+\Omega(G))$ is $\Q Y\cap(T_{G'}+\Q\Omega(G))$, which gives $\lambda$; the case $G'=0$ gives $\kappa$.
\end{proof}

So whether a combination of data is ``lost'' to $G'$ is decided in $T_G$, coordinate by coordinate, and not on the image
of $T_G$ in a smaller space; this is what makes the codimension-two arguments work.

\begin{lemma}[subgroups]\label{lem:subgroups}
Let $G=\Ga^{d_0}\times\Gm^{d_1}\times\prod_cE_c^{m_c}$ with $E_c$ pairwise non-isogenous elliptic curves over $\Qb$. Every
connected algebraic subgroup is $G'=H_0\times T_M\times\prod_cB_c$ with $H_0\subset\Ga^{d_0}$ a vector subgroup,
$T_M\subset\Gm^{d_1}$ a subtorus with $T_{T_M}=\C\otimes_\Q M$ for a subspace $M\subset\Q^{d_1}$, and $B_c\subset E_c^{m_c}$
abelian subvarieties. If $E_c$ has CM by $k_c$ and period $\Omega_c$, then $\Lie B_c=\C\cdot N_c$ for a $k_c$-subspace
$N_c\subset k_c^{m_c}$, and $\dim_\C B_c=\dim_{k_c}N_c$.
\end{lemma}

\begin{proof}
Let $L=\Ga^{d_0}\times\Gm^{d_1}$, $A=\prod_cE_c^{m_c}$, $L'=(G'\cap L)^0$, $A'=(G'\cap A)^0$. The kernel of $G'\to A$ has identity
component $L'$, so $G'/L'$ is isogenous to the abelian variety $p_A(G')$; the kernel of $G'\to L$ has identity component
$A'$, so $G'/A'$ is isogenous to the linear group $p_L(G')$. The connected group $G'/(L'+A')$ is a quotient of both, hence
complete and affine, hence trivial: $G'=L'\times A'$. A connected commutative linear group is the product of its unipotent
part and its torus, and $\Hom(\Ga,\Gm)=\Hom(\Gm,\Ga)=0$, so $L'=H_0\times T_M$. Since $\Hom(E_c,E_{c'})=0$ for $c\ne c'$,
Goursat's lemma and a dimension count give $A'=\prod_cB_c$. If $E_c$ has CM, the lattice $\Lie B_c\cap\Lambda_c^{m_c}$ spans
$\Lie B_c$ over $\R$ and lies in $(k_c\Omega_c)^{m_c}$; so $\Lie B_c=\C\cdot N_c$ with $N_c=\Omega_c^{-1}(\Lie B_c\cap
(k_c\Omega_c)^{m_c})$, the intersection of a $\C$-space with a $k_c$-space, hence a $k_c$-subspace of $k_c^{m_c}$; and
$k_c$-independent vectors of $k_c^{m_c}$ are $\C$-independent, so $\dim_\C B_c=\dim_{k_c}N_c$.
\end{proof}

\subsection{Transcendence inputs}\label{sec:inputs}

\emph{Schneider--Lang} \cite[Ch.~III, Thm.~1]{La66}: let $F$ be a number field and $f_1,\dots,f_r$ meromorphic functions of finite order, at
least two of them algebraically independent, such that $F[f_1,\dots,f_r]$ is stable under $d/dz$. Then the set of $z\in\C$ at
which all $f_i$ are regular with $f_i(z)\in F$ is finite. (Lean: \texttt{LSG.schneiderLang} in \cite{LSG}, in the form with a
common entire denominator; for the functions below one takes a power of a product of $\sigma$-functions.) We also use:
\begin{itemize}
\item[(W)] $\Lg\cap\Qb\Lg_E=\{0\}$ for an elliptic curve $E$ over $\Qb$ \cite{Wu89}. (If $0\ne z=cv$ with $e^z\in\Qb$,
$c\in\Qb^\times$, $v\in\Lg_E$, then $(z,v)$ is a logarithm of an algebraic point of $\Gm\times E$ on the $\Qb$-line $\C(c,1)$,
which is the tangent space of no connected algebraic subgroup.)
\item[(GS)] If $\lambda\in\Lg\setminus\{0\}$ and $c\in\Qb\setminus\Q$ then $c\lambda\notin\Lg$ (Gel'fond--Schneider).
\item[(S)] Every $u\in\Lg_E\setminus\{0\}$ is transcendental (Schneider \cite{Sch37}).
\end{itemize}

\begin{lemma}\label{lem:inputs}
Let $E_1,E_2,E_3$ be elliptic curves over $\Qb$ and $u_j\in\Lg_{E_j}$ logarithms of non-torsion points.
\begin{enumerate}
\item[(a)] For $\lambda\in\Lg\setminus\{0\}$, the numbers $\lambda$ and $u_1$ are linearly independent over $\Q$.
\item[(b)] If $E_1\not\sim E_2$, then $u_1,u_2$ are linearly independent over $\Q$.
\item[(c)] If $E_2\not\sim E_3$ and $\Omega_2,\Omega_3$ are nonzero periods of $E_2,E_3$, then $\Omega_2/\Omega_3\notin\Q$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Both are nonzero. Suppose $u_1=r\lambda$ with $r\in\Q^\times$. The functions $e^z$, $\wp_1(rz)$, $\wp_1'(rz)$ have order
$\le2$ and generate a ring stable under $d/dz$ over $F=\Q(e^\lambda,r,g_2,g_3,\wp_1(u_1),\wp_1'(u_1))$, with $e^z$ and
$\wp_1(rz)$ algebraically independent ($e^z$ is entire, non-constant and not elliptic). At the pairwise distinct points
$z_m=m\lambda$ ($m\ge1$) the values are $e^{m\lambda}$, $\wp_1(mu_1)$, $\wp_1'(mu_1)$, which lie in $F$ by the addition law, with no
poles because $u_1$ is not torsion. This contradicts Schneider--Lang.

(b) Suppose $u_2=ru_1$, $r\in\Q^\times$. The functions $\wp_1(z),\wp_1'(z),\wp_2(rz),\wp_2'(rz)$ have order $\le2$ and generate a
differentially stable ring; $\wp_1(z)$ and $\wp_2(rz)$ are algebraically independent because $E_1\not\sim E_2$. At $z_m=mu_1$
the values are the coordinates of $mP_1$ and $mP_2$ (up to the factor $2$), in one number field, and no pole occurs.
Schneider--Lang gives a contradiction.

(c) Suppose $\Omega_2/\Omega_3\in\Q$. Then $\Q\Omega_2=\Q\Omega_3=\Q\omega_0$ with $\omega_0$ chosen so that
$\Lambda_2\cap\Q\omega_0=\Z\omega_0$, and $\Lambda_3\cap\Q\omega_0=\Z(a/b)\omega_0$ with $a,b\ge1$ coprime. Put $c=2b$ and
$z_m=(m+1/c)\omega_0$, $m\in\Z$. Then $z_m\notin\Lambda_2$, and $z_m\notin\Lambda_3$: otherwise $(mc+1)b/(ac)\in\Z$, so $c\mid(mc+1)b$,
so $2b\mid b$ since $\gcd(c,mc+1)=1$. Modulo $\Lambda_2$ all $z_m$ equal $\omega_0/c$, and modulo $\Lambda_3$ they lie in the finite
group $(1/c)\Z\omega_0/\Z(a/b)\omega_0$, so $\wp_2,\wp_2',\wp_3,\wp_3'$ take finitely many values at the $z_m$, all algebraic
(torsion values), hence in one number field. The functions $\wp_2,\wp_3$ are algebraically independent because
$E_2\not\sim E_3$, and the ring they generate with their derivatives is differentially stable. Infinitely many points
contradict Schneider--Lang.
\end{proof}

\noindent Part (a) also follows from (W), and (b), (c) from W\"ustholz's theorem. For $\lambda\in2\pi i\Q^\times$, (a) says
$u_1\notin2\pi i\Q$.

\section{The schema: period lines of weight $(2,2,2)$}\label{sec:schema}

Fix CM elliptic curves $E_c$ over $\Qb$ ($c$ in a finite index set) with pairwise distinct CM fields $k_c$ and nonzero
periods $\Omega_c$, a number field $K$ containing the compositum of the $k_c$, $n=[K:\Q]$, a $\Q$-basis $\theta_1,\dots,\theta_n$ of $K$ and, for
each $c$, a $k_c$-basis $\varphi^c_1,\dots,\varphi^c_{n/2}$ of $K$; write $\theta_k=\sum_la^c_{kl}\varphi^c_l$ with
$a^c_{kl}\in k_c$.

\begin{definition}\label{def:config}
A \emph{period-line configuration} consists of:
\begin{itemize}
\item three \emph{columns} $j=1,2,3$, each with two \emph{slots of weight one}, each being $\Gm$ or one of the curves $E_c$,
and possibly a third slot $\Ga$ (of weight zero); no column has two $\Gm$ slots, two copies of one curve or two $\Ga$
slots, but a curve may occur in several columns (once per column);
\item for each column $j$ a nonzero period $P_j$ of one of its slots of weight one ($P_j\in2\pi i\Q^\times$ for $\Gm$,
$P_j\in\Lambda_c$ for $E_c$);
\item two complex numbers $x_1,x_2$ and, for each $i\in\{1,2\}$ and each column $j$, a slot $s(i,j)$ of column $j$ that
\emph{receives the entry} $x_iP_j$.
\end{itemize}
The configuration is \emph{algebraic} if every entry is a logarithm of an algebraic point of its slot: $x_iP_j\in\Lg$ if
$s(i,j)$ is $\Gm$, $x_iP_j\in\Lg_{E_c}$ if it is $E_c$, $x_iP_j\in\Qb$ if it is $\Ga$. For a slot $s$ of column $j$ put
$e_{is}=x_iP_j$ if $s=s(i,j)$ and $e_{is}=0$ otherwise.
\end{definition}

The \emph{relation space} of a slot $s$ is a subspace of $F_s^2$, where $F_s$ is $\Q$, $k_c$ or $K$:
\begin{align*}
R_s&=\{(a,b)\in\Q^2: ae_{1s}+be_{2s}\in2\pi i\Q\} &&\text{if $s$ is $\Gm$},\\
R_s&=\{(a,b)\in k_c^2: ae_{1s}+be_{2s}\in k_c\Omega_c\} &&\text{if $s$ is a copy of $E_c$},\\
R_s&=\{(a,b)\in K^2: ae_{1s}+be_{2s}=0\} &&\text{if $s$ is $\Ga$},
\end{align*}
and $K R_s\subset K^2$ denotes its $K$-span. A slot that receives no entry has $R_s=F_s^2$. If the nonzero entries of a
curve slot are linearly independent over $k_c$ together with $\Omega_c$ (resp.\ those of a $\Ga$ slot over $K$), which we
call condition (I) for $s$, then $R_s$ is the coordinate subspace on which the $i$-th coordinate vanishes for each $i$ with $e_{is}\ne0$; this is the case in all our
instances. For subspaces defined over $\Q$, $\dim_K$ of an intersection of $K$-spans equals $\dim_\Q$ of the intersection; for such a
space we write its $\Q$-points (as $\Q\times0$ for $\{(a,0)\}$), since only $KR_s$ matters.
A copy $s$ of $E_c$ that receives an entry is \emph{separated} if the $k_c$-span of $e_{1s},e_{2s}$ meets the $k_c$-span of
$\Omega_c$ and of the entries of the other copies of $E_c$ only inside $k_c\Omega_c$; it is separated whenever no other copy of
$E_c$ receives an entry.

\begin{definition}\label{def:layout}
A \emph{layout} is a family $\sL=(H,P,(U_c)_c)$ of complex subspaces of $\C^3$, with $H$ (resp.\ $P$) contained in the span
of the $e_j$ for the columns $j$ that have a $\Ga$ (resp.\ $\Gm$) slot and $U_c$ in the span of the $e_j$ for the columns in
which $E_c$ occurs. Put $U=H+P+\sum_cU_c$ and $w(\sL)=\dim P+\sum_c\dim U_c$ ($H$ has weight zero). The $\Ga$ slot of column
$j$ is \emph{dead} in $\sL$ if $H\subset\{x_j=0\}$, and the $\Gm$ slot of column $j$ is dead if $P\subset\{x_j=0\}$. The copy of
$E_c$ in column $j$ is dead if $U_c\subset\{x_j=0\}$, and also if it is separated and $e_j\notin U_c$. Let
$r(\sL)=\dim_K\bigcap_{s\text{ dead}}KR_s$ (the intersection over no slot being $K^2$). Finally, let
$\varepsilon_i=(e_{is})_s\in\C^h$, $s$ running over the $h$ $\Ga$ slots; if $\dim\,(\C\varepsilon_1+\C\varepsilon_2)>\dim H$, replace
$r(\sL)$ by $\min(r(\sL),1)$. If $\dim H=1$ and $H$ has nonzero coordinates in two columns whose $\Ga$ slots $s,s'$
satisfy $e_{1s}\ne0=e_{2s}$ and $e_{2s'}\ne0=e_{1s'}$, and $\bigcap_{s\text{ dead}}KR_s$ lies in $K\times0$ or in $0\times K$, replace
$r(\sL)$ by $0$.
\end{definition}

The second rule for curves (the \emph{graph rule}) is what lets a graph subgroup between two copies of $E_c$ kill a copy
that carries entries; when two copies carry related entries, only the first rule (the \emph{support rule}) is available.
The last two clauses (the \emph{diagonal rules}) handle a vector subgroup that meets several $\Ga$ slots without being a
product of coordinate lines: such a subgroup keeps those slots alive, but cannot contain the entries of both data, and a
line through two slots that carry entries of different data cannot contain a combination of one datum alone.

\begin{theorem}[schema]\label{thm:schema}
Suppose that every layout $\sL$ with $\dim U\le2$ satisfies
\begin{equation}\label{eq:crit}
2\,r(\sL)+2\,w(\sL)<1+5\dim U .
\end{equation}
Then the period-line configuration is not algebraic.
\end{theorem}

Theorem~\ref{thm:schema} is proved modulo Theorem~\ref{thm:W88}; (\ref{eq:NR}) holds automatically, and the group is of the
form covered by \cite{LSG}. Condition (\ref{eq:crit}) is a finite check. At $\dim U=0$ it says $r=0$: no nonzero
combination of the data is a period in every slot. On a line it allows $r\le2,1,0$ for $w=0,1,2$;
at an axis $U=\C e_j$ with $w=2$ this asks that the slots outside column $j$ have $\bigcap KR_s=0$. On a plane it allows
$r\le1$ when $w=4$ (for a coordinate plane with $P$ and the $U_c$ maximal, the dead slots are those of the third column)
and holds automatically when $w\le3$.

\begin{proof}
\emph{Group and line.} For each slot of weight one take the factor $\Gm^n$ (coordinates $z_{s,k}$) or $E_c^{n/2}$
(coordinates $w_{s,l}$), and for each $\Ga$ slot the factor $\Ga$ (coordinate $a_s$); let $G$ be the product over all
slots: $d_0=h$ with $h\le3$ the number of $\Ga$ slots, $d_1=gn$ with $g\le3$ the number of $\Gm$ slots, $d_2=(6-g)n/2$,
$d=3n+gn/2+h$ and $d_1+2d_2=6n$. Let $\Psi\colon T_G(\C)\to\C^3$ have $j$-th coordinate the sum, over the slots $s$ of
column $j$, of $\sum_k\theta_kz_{s,k}$ (if $s$ is $\Gm$), $\sum_l\varphi^c_lw_{s,l}$ (if $s$ is $E_c$) or $a_s$ (if $s$ is
$\Ga$). $\Psi$ is onto with coefficients in $K$. Put $V=\Psi^{-1}(\C(P_1,P_2,P_3))$, so $N=d-2$, and $W=\ker\Psi$, defined
over $\Qb$.

\emph{Lifts.} For $i\in\{1,2\}$ and $k\le n$ let $\yh_{ik}$ have, in the slot $s(i,j)$ of each column $j$, the coordinate
$z_{s,k}=x_iP_j$ (if $\Gm$), $w_{s,l}=a^c_{kl}x_iP_j$ for all $l$ (if $E_c$) or $a_s=\theta_kx_iP_j$ (if $\Ga$), and $0$
elsewhere; let $\yh_{0k}$ be defined in
the same way with $x_i$ replaced by $1$ and placed in the slot that carries $P_j$. Then $\Psi(\yh_{ik})=\theta_kx_i(P_1,P_2,P_3)\in
V$ ($x_0:=1$). Choose $D\in\Z_{>0}$ with $Da^c_{kl}\in\mathrm{End}(E_c)$ and $D\yh_{0k}\in\Omega(G)$ for all $c,k,l$ (possible since
$\Q\otimes\mathrm{End}(E_c)=k_c$ and $\Q\Lambda_c=k_c\Omega_c$), and let $Y$ be the subgroup generated by the $D\yh_{ik}$. If the
configuration is algebraic, then $\exp_GY\subset G(\Qb)$: each curve coordinate of an element of $Y$ is $\gamma_1v_1+\gamma_2v_2+\omega$
with $\gamma_i\in\mathrm{End}(E_c)$, $v_i\in\Lg_{E_c}$ and $\omega\in\Lambda_c$, hence the logarithm of an algebraic point;
each $\Gm$ coordinate is a $\Z$-combination of elements of $\Lg$ and of $2\pi i\Q$ lying in $\Lg$; each $\Ga$ coordinate is
algebraic.

\emph{Subgroups and weights.} By Lemma~\ref{lem:subgroups}, $G'=H_0\times T_M\times\prod_cB_c$, with $H_0\subset\Ga^h$ a vector
subgroup, $B_c$ inside the product of the copies of $E_c$ and $\Lie B_c=\C N_c$. Since each column has at most one $\Ga$
slot, $\Psi$ maps $T_{\Ga^h}$ injectively, and $H:=\Psi(T_{H_0})$ has $\dim H=\dim H_0$; the $s$-coordinate of $v\in
T_{H_0}$ is the $j$-th coordinate of $\Psi(v)$, for $s$ the $\Ga$ slot of column $j$. Since each column has at most one
$\Gm$ slot, the map $\iota\colon\Q^{gn}\to K^3$ given
by $\theta$ is injective, $\Psi(T_{T_M})=P:=\C\iota(M)$, and $\dim M\le n\dim P$ (vectors of $K^3$ that are independent over
$K$ are independent over $\C$). Likewise the map $\iota_c\colon N_c\to K^3$ given by the $\varphi^c$ is $k_c$-linear and
injective (no column has two copies of $E_c$), $\Psi(\Lie B_c)=U_c:=\C\iota_c(N_c)$, and $2\dim B_c=\dim_\Q N_c\le n\dim U_c$.
So $G'$ defines a layout $\sL(G')=(H,P,(U_c))$ with $U=\Psi(T_{G'})$ and $\wt\,G':=\dim T_M+2\sum_c\dim B_c\le
n\,w(\sL(G'))$; and $U=0$ forces $G'=0$. Moreover $\delta_1+2\delta_2=6n-\wt\,G'$ (the vector part $H_0$ enters only
$\delta_0$, which does not occur in (\ref{eq:41})), $\delta-\tau=3-\dim U$ (since $W=\ker\Psi$: $\tau=(d-3)-(\dim
G'-\dim U)$), and $d-N=2$.

\emph{Dead slots.} Let $y=\sum_{i,k}c_{ik}\yh_{ik}$ ($c_{ik}\in\Q$, $i\in\{0,1,2\}$) lie in $T_{G'}+\Q\Omega(G)$, and let $s$ be
a slot that is dead in $\sL(G')$. Put $g_i=\sum_kc_{ik}\theta_k\in K$; the map $(c_1,c_2)\mapsto(g_1,g_2)$ is a $\Q$-linear
isomorphism $\Q^n\times\Q^n\to K^2$. We claim $(g_1,g_2)\in KR_s$. By Lemma~\ref{lem:subgroups}, $T_{G'}+\Q\Omega(G)=T_{H_0}\times(\C\otimes
M+\Q\Omega(\Gm^{gn}))\times\prod_c(\C N_c+\Q\Omega(E_c^{(\cdot)}))$, a product over the vector, torus and $E_c$-parts; in
particular the projection of $y$ to any slot lies in the projection of $T_{G'}+\Q\Omega(G)$ to that slot.

If $s$ is the $\Ga$ slot of column $j$, then $H\subset\{x_j=0\}$ makes the projection of $T_{H_0}$ to $s$ zero, so
$a_s(y)=g_1e_{1s}+g_2e_{2s}=0$, i.e.\ $(g_1,g_2)\in R_s=KR_s$. If $s$ is the
$\Gm$ slot of column $j$, then $\iota(M)\subset\{x_j=0\}$ forces the $s$-coordinates of every vector of
$M$ to vanish, so the projection of $T_{T_M}$ to $s$ is $0$ and $z_{s,k}(y)=c_{1k}e_{1s}+c_{2k}e_{2s}+c_{0k}P_j[s\text{ carries }P_j]\in2\pi i\Q$; as $P_j\in2\pi i\Q$ when $s$ carries it,
$(c_{1k},c_{2k})\in R_s$ for all $k$, i.e.\ $(g_1,g_2)\in R_s\otimes_\Q K=KR_s$.

Let $s$ be the copy of $E_c$ in column $j$. The $E_c$-part of $y$ is
$\sum_i\sum_{s'}e_{is'}\gamma_i^{(s')}$ plus an element of $(k_c\Omega_c)^{(\cdot)}$, where $s'$ runs over the copies of $E_c$,
$\gamma_i=(\gamma_{il})_l=(\sum_kc_{ik}a^c_{kl})_l\in k_c^{n/2}$, and $\gamma_i^{(s')}$ is $\gamma_i$ placed in copy $s'$. Note
$g_i=\sum_l\gamma_{il}\varphi^c_l$, so that $(g_1,g_2)=\sum_l(\gamma_{1l},\gamma_{2l})\varphi^c_l$, and $\iota_c(v^{(s')})=(\sum_lv_l\varphi^c_l)e_{j'}$
for $v\in k_c^{n/2}$ and $s'$ in column $j'$. If $U_c\subset\{x_j=0\}$, then every vector of $N_c$ has zero copy-$s$ coordinates
(its image under $\iota_c$ has $j$-th coordinate $\sum_l\varphi^c_lv_{s,l}$, and the $\varphi^c_l$ are $k_c$-independent), so
the copy-$s$ coordinates of $y$ lie in $k_c\Omega_c$: $\gamma_{1l}e_{1s}+\gamma_{2l}e_{2s}\in k_c\Omega_c$, i.e.\
$(\gamma_{1l},\gamma_{2l})\in R_s$, for all $l$, hence $(g_1,g_2)\in KR_s$. If instead $s$ is separated and $e_j\notin U_c$, let
$\varpi$ be a $k_c$-linear map with kernel $N_c$, extended $\C$-linearly (kernel $\C N_c$). Membership in $\C
N_c+(k_c\Omega_c)^{(\cdot)}$ gives, coordinate by coordinate,
\[
\textstyle\sum_ie_{is}\,\varpi(\gamma_i^{(s)})\in\Omega_c\cdot k_c^{(\cdot)}-\sum_i\sum_{s'\ne s}e_{is'}\,\varpi(\gamma_i^{(s')}).
\]
The left side has coordinates in the $k_c$-span of $e_{1s},e_{2s}$, the right side in the $k_c$-span of $\Omega_c$ and the
entries of the other copies; as $s$ is separated, both sides lie in $k_c\Omega_c$, so every coordinate of
$(\varpi(\gamma_1^{(s)}),\varpi(\gamma_2^{(s)}))$ lies in $R_s$. Let $(\mu_1,\mu_2)\in k_c^2$ vanish on $R_s$ (i.e.\ $\mu_1a+\mu_2b=0$
for $(a,b)\in R_s$). Then $\varpi((\mu_1\gamma_1+\mu_2\gamma_2)^{(s)})=0$, so $(\mu_1\gamma_1+\mu_2\gamma_2)^{(s)}\in N_c$ and
$\iota_c$ of it, $(\mu_1g_1+\mu_2g_2)e_j$, lies in $U_c$; as $e_j\notin U_c$, $\mu_1g_1+\mu_2g_2=0$. This holds for all such
$(\mu_1,\mu_2)$, so $(g_1,g_2)\in KR_s$, which gives the claim.

\emph{Counting.} The vectors $\yh_{0k}$ lie in $\Q\Omega(G)$, so the condition $y\in T_{G'}+\Q\Omega(G)$ does not involve $c_0$.
Put $S(G')=\{(c_1,c_2)\in\Q^n\times\Q^n:\sum_{i\in\{1,2\},k}c_{ik}\yh_{ik}\in T_{G'}+\Q\Omega(G)\}$. The claim maps
$S(G')$ injectively into $\bigcap_{s\text{ dead}}KR_s$. Moreover the $\Ga$-part of $\sum_{i\ge1}c_{ik}\yh_{ik}$ is
$g_1\varepsilon_1+g_2\varepsilon_2$, which for $(c_1,c_2)\in S(G')$ lies in $T_{H_0}$; so the image of $S(G')$ also lies in the kernel of the
$K$-linear map $K^2\to\C^h/T_{H_0}$, $g\mapsto g_1\varepsilon_1+g_2\varepsilon_2$, and that kernel is a proper $K$-subspace when
$\varepsilon_1,\varepsilon_2$ do not both lie in $T_{H_0}$, in particular when $\dim(\C\varepsilon_1+\C\varepsilon_2)>\dim H_0=\dim H$. In the
situation of the second diagonal rule, $T_{H_0}=\C v$, and the $s$- and $s'$-coordinates of $v$ are the $j$-th and $j'$-th
coordinates of $\Psi(v)$, which spans $H$, so both are nonzero. If $(g_1,0)$ lies in the kernel, then $g_1\varepsilon_1=\mu v$ for
some $\mu\in\C$; the $s'$-coordinate gives $0=\mu v_{s'}$, so $\mu=0$, and the $s$-coordinate gives $g_1e_{1s}=0$, so $g_1=0$;
likewise for $(0,g_2)$. So the kernel meets $K\times0$ and $0\times K$ only in $0$, and its intersection with a subspace of
either axis is $0$. In all cases the image of $S(G')$ lies in a $K$-space of dimension $r(\sL(G'))$ (as modified by the
diagonal rules), so $\dim_\Q S(G')\le n\,r(\sL(G'))$. For $G'=0$ every slot is dead and $U=0$, so
(\ref{eq:crit}) gives $r=0$ and $S(0)=0$. If $\sum c_{ik}\yh_{ik}=0$, then $\sum_{i\ge1}c_{ik}\yh_{ik}\in\Q\Omega(G)$, so
$(c_1,c_2)\in S(0)=0$; applying $\Psi$ gives $\sum_kc_{0k}\theta_k=0$, so $c_0=0$. Thus the $3n$ vectors $\yh_{ik}$ are
$\Q$-independent. By
Lemma~\ref{lem:lift}, $\rk Y=3n$, $\kappa=n$ and $\lambda=2n-\dim S(G')\ge n(2-r)$. Inequality (\ref{eq:41}) would read
$2(\lambda+6n-\wt\,G')\le(3-\dim U)\cdot5n$; its left side is at least $2n(8-r-w)$, with $(r,w)$ those of $\sL(G')$, and
(\ref{eq:crit}) gives $2(8-r-w)>5(3-\dim U)$ when $\dim U\le2$, while $\delta>\tau$ excludes $\dim U=3$. So no $G'$ satisfies the
conclusion of Theorem~\ref{thm:W88}. Its hypotheses hold: $N<d$, $W$ is defined over $\Qb$, $Y\subset V$ is finitely generated
with $\exp_GY\subset G(\Qb)$, and (\ref{eq:NR}) reads $2(d-2)=6n+gn+2h-4\ge gn+2h+n$.
\end{proof}

\begin{remark}[the criterion is the boundary of the method]\label{rem:schema-boundary}
The proof uses about the numbers only the dead-slot bound $\dim S(G')\le n\,r$. Conversely, if (\ref{eq:crit}) fails at a
layout realised by a subgroup $G'$ that is a product over slots ($H$, $P$ and the $U_c$ spanned by coordinate vectors, each
$B_c$ a product of whole copies $E_c^{n/2}$), then for $G'$ one has $\dim S(G')=n\,r$ and $\wt\,G'=n\,w$ (with the actual relation spaces), so $G'$ satisfies
(\ref{eq:41}) exactly when (\ref{eq:crit}) fails; for such $G'$ the diagonal rules change nothing, because the dead $\Ga$ slots already give the
kernel condition. For other subgroups (diagonal
subtori, graphs between live copies) the live slots give further constraints, which the criterion ignores; and for a curve
whose copies carry related entries, the support rule replaces the graph rule. So
(\ref{eq:crit}) is sufficient, and sharp for the dead-slot bound. Lemma~\ref{lem:kappa1} shows that among codimension-two lines with one period vector and two data,
weights $(2,2,2)$ are forced once no projection to $\C^2$ already gives the result; a $\Ga$ slot has weight zero, so it can
only be a third slot in its column. So Theorem~\ref{thm:schema} covers the part of that class with at most one $\Gm$ slot, one copy of each curve and one $\Ga$
slot per column; when the relation spaces are not known, it is applied case by case, over the combinations of relation spaces that
the known transcendence results leave possible ($r$ only grows with the $R_s$, so each case may take its relation spaces
as large as allowed; but two relations that together contradict a known result, say by making a transcendental period
ratio algebraic, need not be allowed at the same time). The comparison with an exhaustive computer enumeration is in Remark~\ref{rem:enum}.
\end{remark}

\section{Proof of Theorems \ref{thm:T94} and \ref{thm:T94p}}\label{sec:T94proof}

\subsection{The configuration}\label{sec:setup}
Let $E_1,E_2,E_3$, $\alpha$, $u$ be as in Theorem~\ref{thm:T94} and suppose the four numbers are algebraic. Put $t_1=1$, $t_2=t$,
$t_3=t'$. Column $j$ has slots $\Gm$ and $E_j$, with $P_j=\Omega_j$ carried by $E_j$; $x_1=\log\alpha/\Omega_1$ places all its entries
$t_j\log\alpha$ in the $\Gm$ slots; $x_2=u/\Omega_1$ places $u$ in $E_1$ and $t_ju$ in the $\Gm$ slots of columns $2,3$. The
configuration is algebraic, and (I) for $E_1$ says $u\notin k_1\Omega_1$. The relation spaces are
\[
R_{\Gm,1}=\{(a,b):a\log\alpha\in2\pi i\Q\},\qquad R_{E_1}=\Q\times0,
\]
\[
R_{\Gm,j}=R_j:=\{(a,b):t_j(a\log\alpha+bu)\in2\pi i\Q\}\quad(j=2,3),
\]
and $R_{E_2}=R_{E_3}=\Q^2$.

\begin{lemma}\label{lem:R}
$\dim R_j\le1$ and $R_2\cap R_3=0$. If $\alpha$ is not a root of unity, $R_{\Gm,1}=0\times\Q$.
\end{lemma}

\begin{proof}
The last claim: $a\log\alpha\in2\pi i\Q$ with $a\ne0$ would make $\alpha$ a root of unity. If $\dim R_j=2$ then $t_j\log\alpha=2\pi ir$
and $t_ju=2\pi ir'$ with $r,r'\ne0$, so $u/\log\alpha\in\Q$, contrary to Lemma~\ref{lem:inputs}(a). If $0\ne(a,b)\in R_2\cap R_3$,
then $w=a\log\alpha+bu\ne0$ by Lemma~\ref{lem:inputs}(a), and $tw,t'w\in2\pi i\Q^\times$, so $\Omega_2/\Omega_3=t/t'\in\Q$, contrary to
Lemma~\ref{lem:inputs}(c).
\end{proof}

\subsection{The criterion}\label{sec:table}
First let $\alpha$ not be a root of unity. In a layout, $P\subset\C^3$ and $U_j\subset\C e_j$. We check (\ref{eq:crit}):
\begin{itemize}
\item $\dim U=0$: every slot is dead and $R_{\Gm,1}\cap R_{E_1}=0$, so $r=0<\tfrac12$.
\item $U$ a line off the axes: every $U_j=0$, so $E_1$ is dead and $r\le1$; $w\le1$; $2+2<6$.
\item $U=\C e_1$: $P\subset\C e_1$, so $\Gm$-columns $2,3$ are dead and $r\le\dim(R_2\cap R_3)=0$; $w\le2$; $4<6$.
\item $U=\C e_2$ or $\C e_3$: $\Gm$-column $1$ and $E_1$ are dead, $r=0$, $w\le2$; $4<6$.
\item $U=\{x_1=0\}$: $\Gm$-column $1$ and $E_1$ are dead, $r=0$, $w\le4$; $8<11$.
\item $U=\{x_3=0\}$ (resp.\ $\{x_2=0\}$): $\Gm$-column $3$ (resp.\ $2$) is dead, $r\le1$, $w\le4$; $10<11$.
\item $U$ another plane: it contains at most one axis, so $w\le2+1$ and, with $r\le2$, $10<11$.
\end{itemize}
Theorem~\ref{thm:schema} gives the contradiction. In terms of (\ref{eq:41}) the smallest margin of these bounds is $n$, at
$G'=0$ ($16n>15n$) and at the planes other than $\{x_1=0\}$ ($6n>5n$).

\begin{proposition}[the case $\lambda\in2\pi i\Q^\times$]\label{prop:caseB}
Theorem~\ref{thm:T94} holds when $\alpha$ is a root of unity, i.e.\ for $\lambda=2\pi ir$, $r\in\Q^\times$.
\end{proposition}

\begin{proof}
Now $R_{\Gm,1}=\Q^2$. Since $t_j\notin\Q$ (Lemma~\ref{lem:inputs}(c) for $(E_1,E_j)$), $(1,0)\notin R_j$, so $\dim R_j\le1$, and
$R_j\cap(\Q\times0)=0$. And $R_2\cap R_3=0$: for $0\ne(a,b)$ in both, $w=2\pi ira+bu\ne0$ by Lemma~\ref{lem:inputs}(a) (with
$\lambda=2\pi i$), and $tw,t'w\in2\pi i\Q^\times$ give $t/t'\in\Q$. The check of \S\ref{sec:table} changes only where $\Gm$-column $1$
was used: at $\dim U=0$, $R_{E_1}\cap R_2=0$; at $U=\C e_2$ (resp.\ $\C e_3$), $E_1$ and $\Gm$-column $3$ (resp.\ $2$) are dead,
and $R_{E_1}\cap R_3=0$; at $U=\{x_1=0\}$, only $E_1$ contributes ($R_{\Gm,1}=\Q^2$), $r\le1$, $w\le4$, $10<11$. Every other line is unchanged.
\end{proof}

\subsection{Theorem \ref{thm:T94p}}\label{sec:T94p}
Let $\lambda=\log\alpha$, $u$, $E_j$ be as in Theorem~\ref{thm:T94p}, and suppose the four numbers are algebraic.
\begin{itemize}
\item If $u\in k_1\Omega_1\setminus\{0\}$, then $tu=a\Omega_2$ with $a\in k_1^\times$, so $tu\in\Lg\cap\Qb\Lg_{E_2}$ and $tu\ne0$,
contrary to (W).
\item If $k_1=k_2$, then $E_1\sim E_2$ and $t\in\Qb^\times$. If $t\notin\Q$, then $\lambda,t\lambda\in\Lg$ contradicts (GS). If $t\in\Q$,
then $tu\in\Qb\Lg_{E_1}\setminus\{0\}$ and $e^{tu}\in\Qb$ contradicts (W). The case $k_1=k_3$ is the same with $t'$.
\item If $k_2=k_3\ne k_1$, then $c=t'/t=\Omega_3/\Omega_2\in\Qb^\times$, and $c\notin\Q$ because $t,t'$ are $\Q$-independent; $\lambda t\ne0$
and $c\lambda t=\lambda t'$ both in $\Lg$ contradict (GS).
\item Otherwise $k_1,k_2,k_3$ are pairwise distinct and $u\notin k_1\Omega_1$: Theorem~\ref{thm:T94} with
Proposition~\ref{prop:caseB}.
\end{itemize}
The case excluded by the hypothesis, $k_2=k_3$ with $\Omega_3/\Omega_2\in\Q$, is outside four exponentials ($t,t'$ dependent).\qed

\section{Theorem \ref{thm:T101} and further instances}\label{sec:companions}

\subsection{Theorem \ref{thm:T101}}
Column $1$ has slots $E_1$ (carrying $P_1=\Omega_1$) and $E_2$; column $2$ has $\Gm$ and $E_2$ (carrying $P_2=\Omega_2$); column $3$
has $\Gm$ and $E_3$ (carrying $P_3=\Omega_3$). The datum $x_1=u_1/\Omega_1$ places $u_1$ in $E_1$ and $tu_1,t'u_1$ in the $\Gm$ slots;
$x_2=u_2/\Omega_1$ places $u_2$ in the copy of $E_2$ in column $1$ and $tu_2,t'u_2$ in the $\Gm$ slots. $E_2$ occurs in columns $1,2$ and receives entries only in column $1$, so that copy is separated. (I) holds since $u_1\notin k_1\Omega_1$, $u_2\notin k_2\Omega_2$. The relation spaces are
$R_{E_1}=0\times\Q$, $R_{E_2,1}=\Q\times0$, $R_{\Gm,j}=R_j:=\{(a,b):t_j(au_1+bu_2)\in2\pi i\Q\}$ for $j=2,3$, and $\Q^2$ for the
copy of $E_2$ in column $2$ and for $E_3$. As in Lemma~\ref{lem:R}, $\dim R_j\le1$ (by Lemma~\ref{lem:inputs}(b)) and $R_2\cap
R_3=0$ (by Lemma~\ref{lem:inputs}(b),(c)).

In a layout, $P\subset\C e_2+\C e_3$, $U_{E_1}\subset\C e_1$, $U_{E_2}\subset\C e_1+\C e_2$, $U_{E_3}\subset\C e_3$, and the copy of
$E_2$ in column $1$ is dead iff $e_1\notin U_{E_2}$.
\begin{itemize}
\item $\dim U=0$: $R_{E_1}\cap R_{E_2,1}=0$.
\item $U=\C e_1$: $P=0$, so both $\Gm$ slots are dead, $r=0$; $w\le2$.
\item $U=\C e_2$, $\C e_3$, or a line off the axes: $e_1\notin U$, so $E_1$ and the column-$1$ copy of $E_2$ are dead, $r=0$; $w\le2$.
\item $U=\{x_3=0\}$: $P\subset\C e_2$, $\Gm$-column $3$ is dead, $r\le1$; $w\le1+1+2=4$; $10<11$.
\item $U=\{x_2=0\}$: $P\subset\C e_3$, $\Gm$-column $2$ is dead, $r\le1$; $w\le1+1+1+1=4$; $10<11$.
\item $U=\{x_1=0\}$: $E_1$ and the column-$1$ copy of $E_2$ are dead, $r=0$; $w\le4$.
\item $U$ another plane: $U\cap(\C e_2+\C e_3)$ and $U\cap(\C e_1+\C e_2)$ are lines and $U$ contains at most one of $e_1,e_3$, so
$w\le3$.
\end{itemize}
Theorem~\ref{thm:schema} gives the contradiction.\qed

\begin{remark}[relaxations]\label{rem:T101p}
If $u_1\in k_1\Omega_1\setminus\{0\}$, then $tu_1\in\Qb^\times\Omega_2$ and $e^{tu_1}\notin\Qb$ by (W). If $k_1=k_2$ (resp.\ $k_3$), then
$t$ (resp.\ $t'$) lies in $\Qb^\times$, so $tu_1$ (resp.\ $t'u_1$) lies in $\Qb\Lg_{E_1}\setminus\{0\}$ and its exponential is not
algebraic by (W). If $k_2=k_3\ne k_1$ and $\Omega_3/\Omega_2\notin\Q$, then $tu_1\ne0$ and $(t'/t)\,tu_1=t'u_1$ with $t'/t\in\Qb\setminus\Q$
contradict (GS). So Theorem~\ref{thm:T101} holds for arbitrary CM curves with $t,t'$ $\Q$-independent, every
$u_1\in\Lg_{E_1}\setminus\{0\}$ and every non-torsion $u_2$. If $u_2\in k_2\Omega_2$, then $tu_2\in\Qb^\times\Omega_2^2/\Omega_1$; that case
is open, and the count has margin $0$.
\end{remark}

\subsection{Further instances}\label{sec:further}
Each of the following is the conclusion of Theorem~\ref{thm:schema} for a configuration with three CM curves $E_1,E_2,E_3$
of pairwise distinct CM fields, nonzero periods $\Omega_j$, $t=\Omega_2/\Omega_1$, $t'=\Omega_3/\Omega_1$.

\begin{theorem}[a Weierstrass entry]\label{thm:T101c}
For $\alpha\in\Qb^\times$ not a root of unity, a fixed determination of $\log\alpha$, and $u\in\Lg_{E_1}\setminus k_1\Omega_1$, the
numbers $\wp_{E_2}(t\log\alpha)$, $\alpha^{t'}$, $e^{tu}$, $e^{t'u}$ are not all algebraic.
\end{theorem}

\begin{proof}
Columns as in \S\ref{sec:setup}; $x_1=\log\alpha/\Omega_1$ places $\log\alpha$ in $\Gm$ (column $1$), $t\log\alpha$ in $E_2$ and
$t'\log\alpha$ in $\Gm$ (column $3$); $x_2=u/\Omega_1$ as in \S\ref{sec:setup}. (I) needs $u\notin k_1\Omega_1$ and $t\log\alpha\notin
k_2\Omega_2$; the latter holds since otherwise $\log\alpha\in\Qb\Omega_1\subset\Qb\Lg_{E_1}$, contrary to (W) (so $t\log\alpha\notin\Lambda_2$
and $\wp_{E_2}(t\log\alpha)$ is finite). Relation spaces: $R_{\Gm,1}=0\times\Q$, $R_{E_1}=\Q\times0$, $R_{E_2}=0\times\Q$,
$R_{\Gm,2}=\{(a,b):btu\in2\pi i\Q\}$, $R_{\Gm,3}=\{(a,b):t'(a\log\alpha+bu)\in2\pi i\Q\}$ (of dimension $\le1$ by
Lemma~\ref{lem:inputs}(a)), $R_{E_3}=\Q^2$; and $(0\times\Q)\cap R_{\Gm,2}\cap R_{\Gm,3}=0$, since $tu,t'u\in2\pi i\Q^\times$ would give
$t/t'\in\Q$. The check: $\dim U=0$ and lines off the axes ($E_1$, $E_2$ dead): $r=0$; $U=\C e_1$ ($E_2$ and $\Gm$-columns $2,3$ dead):
$r=0$; $U=\C e_2,\C e_3,\{x_1=0\}$ ($\Gm$-column $1$ and $E_1$ dead): $r=0$; $U=\{x_3=0\}$ ($\Gm$-column $3$ dead) and
$U=\{x_2=0\}$ ($E_2$ dead): $r\le1$, $w\le4$; other planes: $w\le3$.
\end{proof}

\begin{remark}[more instances]\label{rem:more}
With $E_1,E_2,E_3$ as above, the following are instances of Theorem~\ref{thm:schema}. In the first row
$V=\C(\Omega_1,\Omega_2,\Omega_3)$, column $1$ is $E_1+E_2$ (period $\Omega_1$ on $E_1$, entries $u,u'$ in $E_2$) and columns $2,3$ are
$\Gm+E_2$, $\Gm+E_3$ as in Theorem~\ref{thm:T101}; here $R_{E_2,1}=0$, and the check is that of Theorem~\ref{thm:T101}. In the
last two rows $V=\C(2\pi i,\Omega_1,\Omega_2)$, column $1$ is $\Gm+E_3$ and columns $2,3$ are $E_1+\Gm$, $E_2+\Gm$. In the second row $R_{\Gm,1}=0\times\Q$ and $R_{E_3}=\Q\times0$, and the check is that of \S\ref{sec:table}; in the third
row $R_{\Gm,1}=\Q^2$ and $R_{E_3}=0$, so $r=0$ unless $e_1\in U_{E_3}$, and the remaining lines are as in \S\ref{sec:table}. The
fourth row needs only two curves: $V=\C(2\pi i,\Omega_1,\Omega_2)$, column $1$ is $\Gm$ (carrying $2\pi i$) $+$ a copy of $E_1$
receiving $u,u'$, column $2$ is $\Gm+E_1$ (carrying $\Omega_1$), column $3$ is $\Gm+E_2$; here $E_1$ occurs in two columns but only one copy receives entries, so that copy is separated; it has $R=0$ and is dead unless $e_1\in U_{E_1}$, and in every layout either that copy is dead
($r=0$), or one of the $\Gm$ slots of columns $2,3$ is dead ($r\le1$ with $w\le4$), or all three are live; in the last case
$e_1\in U$ and $U$ contains neither $e_2$ nor $e_3$ (else $P$ lies in $\{x_3=0\}$ or $\{x_2=0\}$), so $U_{E_1}$ is a line,
$U_{E_2}=0$, $w\le3$ and $2r+2w\le10<11$. In each row (I) holds for every curve slot, and $\dim R_{\Gm,j}\le1$, $R_{\Gm,2}\cap R_{\Gm,3}=0$ follow from Lemma~\ref{lem:inputs} and the stated
$k_c$-independence. (These checks were also run by machine.)
\begin{center}
{\small
\begin{tabular}{ll}
\toprule
data & the four numbers, not all algebraic\\\midrule
$u,u'\in\Lg_{E_2}$, with $u,u',\Omega_2$ independent over $k_2$ & $e^{tu}$, $e^{t'u}$, $e^{tu'}$, $e^{t'u'}$\\
$\alpha$ not a root of unity, $u_3\in\Lg_{E_3}\setminus k_3\Omega_3$ & $\alpha^{\Omega_1/2\pi i}$, $\alpha^{\Omega_2/2\pi i}$, $e^{u_3\Omega_1/2\pi i}$,
$e^{u_3\Omega_2/2\pi i}$\\
$u_3,u_3'\in\Lg_{E_3}$, with $u_3,u_3',\Omega_3$ independent over $k_3$ & $e^{u_3\Omega_1/2\pi i}$, $e^{u_3\Omega_2/2\pi i}$, $e^{u_3'\Omega_1/2\pi i}$,
$e^{u_3'\Omega_2/2\pi i}$\\
$u,u'\in\Lg_{E_1}$, with $u,u',\Omega_1$ independent over $k_1$ (no $E_3$) & $e^{u\Omega_1/2\pi i}$, $e^{u\Omega_2/2\pi i}$, $e^{u'\Omega_1/2\pi i}$,
$e^{u'\Omega_2/2\pi i}$\\\bottomrule
\end{tabular}
}
\end{center}
In the last three rows the exponents $\Omega_j/2\pi i$ lie in the classes of \cite{Note}, but those theorems do not allow
an elliptic logarithm as a row; nor does \cite[\S7]{BetaPaper}, since $\Omega/\pi$ is not among its ratios. In the
second row $\log\alpha$ may be replaced by any $\lambda\in\Lg\setminus\{0\}$: for $\lambda\in2\pi i\Q^\times$, $e^{\lambda\Omega_1/2\pi i}\notin\Qb$ by
(W). In the first and third rows the excluded case $u'\in k_cu\setminus\Q u$ is trivially true by Gel'fond--Schneider; for $u'\in\Q u$
the statement reduces to two numbers, which we do not claim. The fourth row is
one of the $66$ configurations of Remark~\ref{rem:enum} that the enumeration's conservative model misses.

Two further instances have a $\Ga$ slot. Let $\beta\in\Qb^\times$. For $u_2\in\Lg_{E_2}\setminus k_2\Omega_2$ the numbers
$e^{\beta t}$, $e^{\beta t'}$, $e^{tu_2}$, $e^{t'u_2}$ are not all algebraic, and for $u_3$ in
$\Lg_{E_3}\setminus k_3\Omega_3$ neither are
$e^{\beta\Omega_1/2\pi i}$, $e^{\beta\Omega_2/2\pi i}$, $e^{u_3\Omega_1/2\pi i}$, $e^{u_3\Omega_2/2\pi i}$. In the first, $V=\C(\Omega_1,\Omega_2,\Omega_3)$,
column $1$ is $E_1+E_2+\Ga$ (period $\Omega_1$ on $E_1$, entry $\beta$ in $\Ga$, entry $u_2$ in $E_2$) and columns $2,3$ are $\Gm+E_2$,
$\Gm+E_3$ as in Theorem~\ref{thm:T101}. In the second, $V=\C(2\pi i,\Omega_1,\Omega_2)$, column $1$ is $\Gm+E_3+\Ga$ (period $2\pi i$,
entries $\beta$ in $\Ga$ and $u_3$ in $E_3$) and columns $2,3$ are $E_1+\Gm$, $E_2+\Gm$. In both, $R_{\Ga}=0\times\Q$, the curve copy in
column $1$ is separated with $R=\Q\times0$, and the $\Gm$ slots of columns $2,3$ have $\dim R_{\Gm,j}\le1$ and
$R_{\Gm,2}\cap R_{\Gm,3}=0$. Write $u$ for $u_2$ (resp.\ $u_3$) and $\tau_2,\tau_3$ for the multipliers $t,t'$ (resp.\
$\Omega_1/2\pi i,\Omega_2/2\pi i$) of columns $2,3$. If $\dim R_{\Gm,j}=2$, then $\tau_j\beta,\tau_ju\in2\pi i\Q^\times$ and
$u/\beta\in\Q$, contrary to (S); for $(a,b)\ne0$ the number $a\beta+bu$ is nonzero by (S), and $\tau_2(a\beta+bu)$,
$\tau_3(a\beta+bu)$ both in $2\pi i\Q^\times$ would give $\Omega_2/\Omega_3\in\Q$ (resp.\ $\Omega_1/\Omega_2\in\Q$), contrary to Lemma~\ref{lem:inputs}(c). The check: at
$\dim U=0$, $r=0$. If $U$ is a line, either $e_1\notin U$, so that the $\Ga$ slot and the curve copy of column $1$ are dead and
$r=0$, or $U=\C e_1$, so that the $\Gm$ slots of columns $2,3$ are dead and $r=0$; and $w\le2$. If $U$ is a plane, $r=2$ needs
all four slots that receive entries to be live, so $e_1\in H\subset U$ and $P$ lies on neither $\{x_2=0\}$ nor
$\{x_3=0\}$; then $U$ contains neither $e_2$ nor $e_3$ (if $e_2\in U$ then $U=\{x_3=0\}$, and $P\subset U$ kills the $\Gm$ slot
of column $3$; likewise for $e_3$). In the first instance $P\subset U\cap\langle e_2,e_3\rangle$ is a line, $U_{E_1}\subset\C e_1$,
$U_{E_2}\subset U\cap\langle e_1,e_2\rangle$ is a line and $U_{E_3}=0$; in the second $P\subset U$, $U_{E_3}\subset\C e_1$ and
$U_{E_1}=U_{E_2}=0$; so $w\le3$. Otherwise $r\le1$, and $w\le4$ (the maximum, attained only at coordinate planes: e.g.\ $1+1+2+0$ at $\{x_3=0\}$ in the
first instance, $2+1+1$ at $\{x_1=0\}$ in the second).
Many further configurations with $\Ga$ slots, with curves receiving entries in two columns, or with Weierstrass entries are
counted in Remark~\ref{rem:enum}; we do not state them.
\end{remark}

\subsection{A two-number by-product}\label{sec:T101a}

\begin{theorem}[strong mixed four exponentials at $\Omega_2/\Omega_1$]\label{thm:T101a}
Let $E_1,E_2$ be elliptic curves over $\Qb$ with complex multiplication by imaginary quadratic fields $k_1\ne k_2$, with
nonzero periods $\Omega_1,\Omega_2$. For $\beta\in\Qb^\times$ and $u\in\Lg_{E_1}\setminus\{0\}$, the two numbers $e^{\beta\Omega_2/\Omega_1}$ and
$e^{u\Omega_2/\Omega_1}$ are not both algebraic.
\end{theorem}

For example, with $\vp=\Gamma(1/4)^2/(2\sqrt{2\pi})=2.6220575542\ldots$ and $\Omega_\rho=\Gamma(1/3)^3/(2^{4/3}\pi)=2.4286506478\ldots$,
the real periods of $y^2=4x^3-4x$ and $y^2=4x^3-4$, one of $e^{\Omega_\rho/\vp}$, $e^{u\Omega_\rho/\vp}$ is transcendental for every
nonzero elliptic logarithm $u$ of an algebraic point of $y^2=4x^3-4x$ (digits from Arb balls,
\file{anc/check\_examples.py}). This is a hyperplane statement, not an instance of Theorem~\ref{thm:schema}.

\begin{remark}\label{rem:T101a-triv}
If $u\in k_1\Omega_1$, then $tu=a\Omega_2$ with $a\in k_1^\times$ and $e^{tu}\notin\Qb$ by (W). If $k_1=k_2$, then $t\in\Qb^\times$ and
$tu\in\Qb\Lg_{E_1}\setminus\{0\}$, so $e^{tu}\notin\Qb$ by (W).
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:T101a}]
So let $u\notin k_1\Omega_1$, and suppose $e^{\beta t},e^{ut}\in\Qb$, $t=\Omega_2/\Omega_1$. Let $K=k_1k_2$, $n=[K:\Q]$, and
\[
G=\bigl(\Ga\times E_1^{n/2}\bigr)\times\bigl(\Gm^n\times E_2^{n/2}\bigr),\qquad d_0=1,\ d_1=n,\ d_2=n,\ d=2n+1,\ d_1+2d_2=3n,
\]
with $\Psi(a,w_1,z,w_2)=\bigl(a+\sum_l\varphi^{1}_lw_{1l},\ \sum_k\theta_kz_k+\sum_l\varphi^{2}_lw_{2l}\bigr)$, $V=\Psi^{-1}(\C(\Omega_1,\Omega_2))$
(a hyperplane, $N=d-1$) and $W=\ker\Psi$. Lifts: $\yh_{1k}$ with $\Ga$-coordinate $\theta_k\beta$ and $z_k=t\beta$; $\yh_{2k}$ with
$E_1$-coordinates $a^1_{kl}u$ and $z_k=tu$; $\yh_{0k}$ with periods in $E_1$ and $E_2$; $D$ chosen as in \S\ref{sec:schema}.
(\ref{eq:41}) reads $\lambda+3n-\wt\,G'\le(2-\dim U)\cdot2n$. Subgroups are $H_0\times T_M\times B_1\times B_2$, and
$U\in\{0,\C e_1,\C e_2\}$ when $\dim U\le1$ ($H_0$, $B_1$ map to $\C e_1$; $T_M$, $B_2$ to $\C e_2$). Dead slots: $\Ga$ dead $\Rightarrow
\sum_kc_{1k}\theta_k\beta=0\Rightarrow c_1=0$; $E_1$ dead $\Rightarrow c_2=0$; the $\Gm$ slot dead $\Rightarrow(c_{1k},c_{2k})\in
R=\{(a,b):t(a\beta+bu)\in2\pi i\Q\}$, and $\dim R\le1$ since $u/\beta\notin\Q$ by (S). So $\kappa=n$, and: at $G'=0$, $\lambda=2n$ and
$5n>4n$; at $U=\C e_1$, the $\Gm$ slot is dead, $\lambda\ge n$, $\wt\le n$, $3n>2n$; at $U=\C e_2$, $\Ga$ and $E_1$ are dead,
$\lambda=2n$, $\wt\le2n$, $3n>2n$. (\ref{eq:NR}): $2\cdot2n\ge n+2+n$ for $n\ge2$. Theorem~\ref{thm:W88} gives a contradiction.
\end{proof}

\noindent Both CM hypotheses are used: with $E_1$ or $E_2$ not CM, the count at $G'=0$ becomes an equality. The
three-column statement ``$e^{\beta t},e^{\beta t'},e^{ut},e^{ut'}$ not all algebraic'' follows.

\section{The limits of the method}\label{sec:limits}

\subsection{The hyperplane count}\label{sec:hyper}
\emph{Model.} A \emph{hyperplane argument} for four exponentials at $s$ uses a group $G=\Gm^2\times\Ga^a\times
\prod(\text{slots})$, the slots being CM elliptic curves, CM eigen-coordinates of CM abelian varieties (read through one
eigen-differential, as in \cite[\S3]{Note}) and universal vector extensions of CM curves; a surjective $\Qb$-linear
$\Psi\colon T_G\to\C^2$ that reads each slot into one coordinate; the line $V=\C(1,s)$; and the hyperplane bound
$\#\{\text{data}\}\le\alpha_{K,\Psi}(G)-\kappa$ \cite[\S5d]{W88}, \cite[(iii)]{RW93}. Write $\alpha_{K,\Psi}(G)=2+w$, where $2$ is the
weight of $\Gm^2$ and $w$ that of the slots: $1$ for a CM curve or eigen-coordinate, $0$ for $\Ga$, and $2+2/n$ for the universal
vector extension of a CM curve read through base and fibre (\cite[p.~361]{RW93}, \cite[\S3.3]{BetaPaper}). A counterexample
gives two data; the argument may add $\kappa$ \emph{period vectors} $(x,sx)\in V$ (both coordinates periods of their slots)
and $e$ \emph{mixed vectors} (one coordinate algebraic, the other a period). The bound gives a contradiction iff
$2+\kappa+e>2+w-\kappa$, that is
\begin{equation}\label{eq:star}
2\kappa+e>w.
\end{equation}

\emph{Types.} By Deligne, Koblitz--Ogus and Anderson \cite{De82,KO79,An82}, every CM period class we use (eigen-periods of
either kind, $\pi$, products and quotients) is $\Qb^\times$ times a monomial with a \emph{type} $f\colon(\Z/N)^\times\to\Z$ such that
$f(u)+f(-u)$ is constant, the \emph{weight} of the type. Algebraic numbers have $f\equiv0$; $2\pi i$ has $f\equiv1$ (weight $2$); an
eigen-period of either kind has a type in $\cE=\{\phi:\phi(u)\in\{0,1\},\ \phi(u)+\phi(-u)=1\}$ (weight $1$); types add under
products. That a number has only one type is a form of the Rohrlich--Lang conjecture and is not known.

\begin{proposition}[pair cost; reach of the hyperplane count]\label{prop:paircost}
\emph{[Proof sketch, relative to the model above.]} Let $s$ be a monomial class of type $f_s$, and suppose every vector used on
$V$ has coordinates that are single monomial classes. A period vector $(x,sx)$ costs fewer than two weight-one slots only if
$x$ or $sx$ is $2\pi i$ (the period of $\Gm$, which is free), which needs $1+f_s\in\cE$ or $1-f_s\in\cE$, that is
$s\in\Qb^\times P/\pi$ or $s\in\Qb^\times\pi/P$ for an eigen-period $P$. A mixed vector needs $s^{\pm1}\in\Qb^\times P$ (an eigen-slot opposite
an algebraic coordinate) or $s^{\pm1}\in\Qb^\times\pi$ (the free period of $\Gm$ opposite an algebraic coordinate). Otherwise each
period vector occupies one slot on each side and adds $1$ to $\kappa$ and $2$ to $w$, so $2\kappa\le w$, $e=0$, and
(\ref{eq:star}) fails. Hence a hyperplane argument proves four exponentials at $s$ only if $s^{\pm1}\in\Qb^\times P\cup\Qb^\times
P/\pi\cup\Qb^\times\pi$.
\end{proposition}

\begin{proof}[Sketch]
A vector $(x,sx)$ needs $(\mathrm{type}(x),\mathrm{type}(x)+f_s)$ to be a pair of allowed slot classes, from $\{0\}$ ($\Ga$ or fibre, not
a period), $\{1\}$ ($\Gm$) and $\cE$ (an eigen-slot). Enumerating the pairs, cost $<2$ occurs only for $\mathrm{type}(x)\in\{0,1\}$ or
$\mathrm{type}(x)+f_s\in\{0,1\}$, which are the listed cases (the pairs $(0,1)$ and $(1,0)$ give $s\in\Qb^\times\pi^{\pm1}$). On one side, two
period vectors cannot share an eigen-slot (each slot carries one $K$-line of periods), and a vector mixing two slots would need a
$\Qb$-linear relation between distinct monomial classes; none is known, and the Lang--Rohrlich conjecture predicts none. This is
where the statement is relative to the model: an unknown linear relation between periods would enlarge $\kappa$.
\end{proof}

\noindent At $s\in\Qb^\times\pi^{\pm1}$ four exponentials is classical: Roy's strong six exponentials theorem with
$x=(\log\alpha,\log\beta,1)$ and $y=(1,\pi)$.

\begin{lemma}[weight test]\label{lem:weight}
The types of $P^{\pm1}$ and $(P/\pi)^{\pm1}$ have weight $\pm1$, and those of $\pi^{\pm1}$ weight $\pm2$. So a monomial whose type has
weight $0$ (or any weight $\ne\pm1,\pm2$) does not have the type of a class in the reach of Proposition~\ref{prop:paircost}; as a
number it can lie in such a class only under a period relation that the Rohrlich--Lang conjecture excludes. The classes
$\Omega_1/\Omega_2$, $\Omega_1\Omega_2/\pi$, $\Omega^2/\pi$ and $B(a/N,b/N)/\Omega$ have weight $0$.
\end{lemma}

\begin{proof}
The weights are $1-1$, $1+1-2$, $2-2$ and $1-1$.
\end{proof}

\begin{remark}[M\"obius closure]\label{rem:mobius}
Strong four exponentials at $s$ says $\dim_{\Qb}(\C(1,s)\cap\Lt^2)\le1$, $\Lt=\Qb+\Qb\Lg$. A matrix $g\in GL_2(\Qb)$ preserves $\Lt^2$ and
maps $\C(1,s)$ to $\C(1,g\cdot s)$; so strong four exponentials at $s$ implies it at every M\"obius image $g\cdot s$. With
\cite[Thm.~S-A]{Note} this gives, for example, $s=\sqrt2+\vp/\pi$ or $s=\vp/(\vp+\pi)$; we do not count these as new. With
Proposition~\ref{prop:paircost}, the hyperplane reach is $PGL_2(\Qb)\cdot\Qb^\times\{P,P/\pi,\pi\}$.
\end{remark}

\subsection{Lines of codimension two}\label{sec:codim2}
\emph{Slot model.} Let $V=\C(P_1,P_2,P_3)\subset\C^3$ be a line and let column $j$ carry slots of total weight $w_j$ (per factor
$n$: $\Gm$ and CM slots weight $1$, $\Ga$ weight $0$), $A=w_1+w_2+w_3$. A datum is a row $(xP_1,xP_2,xP_3)$; an entry is \emph{free}
if it is algebraic (in a $\Ga$ slot), a period of its slot, or the defining logarithm of the datum. With $e$ data outside $G'$
and $\kappa$ period vectors, (\ref{eq:41}) at $G'=0$, at an axis $j$ and at a coordinate plane $(i,j)$ (with $\lambda=en$) is an
obstruction unless, respectively,
\[
e>\tfrac{A-3\kappa}{2},\qquad e>w_j-\kappa,\qquad e>\tfrac{A-2w_k-\kappa}{2}\quad(\{i,j,k\}=\{1,2,3\}).
\]
Projecting to the coordinates $(i,j)$ gives a hyperplane count in $\C^2$ which allows at most $f_{ij}=w_i+w_j-2\kappa_{ij}$ data.

\begin{lemma}[$\kappa=0$]\label{lem:kappa0}
In the slot model, a line with $\kappa=0$ on which two data give a contradiction at $G'=0$ has three columns of weight one. If
moreover each row has the maximal number of free entries allowed by the axis and plane conditions, then up to scaling,
exchanging the rows and permuting the columns, the rows are $(P_1,1,1/P_2)$ and $(P_1P_2,P_2,1)$ with $P_j$ a period of column
$j$, and the coordinate ratios of $V$ are $P_1$, $P_2$, $P_1P_2$ (and their inverses), of nonzero period weight. At a weight-$0$ ratio at least three entries
are not free.
\end{lemma}

\begin{proof}
At $G'=0$, $2>A/2$ gives $A\le3$. A column of weight $0$ carries only $\Ga$, so both data have algebraic entries there and are
$\Qb$-proportional; hence every column has weight one. The axis and plane conditions forbid two periods in one row and two rows
with a period in the same column, and two algebraic entries in one row or column would make the rows or columns
$\Qb$-dependent. So each row has at most two free entries, and four free entries force the stated pattern; its ratios
$P_1,P_2,P_1P_2$ have positive type.
\end{proof}

\noindent \cite[Thm.~P]{Note} is the case $P_1=P_2=\pi$, rows $(\pi,1,1/\pi)$, $(\pi^2,\pi,1)$.

\begin{lemma}[$\kappa=1$]\label{lem:kappa1}
In the slot model with integer weights, let $\kappa=\kappa_{ij}=1$. Two data give a contradiction at $G'=0$, at the axes and at the
coordinate planes, while no projection to $\C^2$ does ($f_{ij}\ge2$ for all $i,j$), iff $(w_1,w_2,w_3)=(2,2,2)$. Then $G'=0$ gives
$16n>15n$; an axis gives $12n>10n$ provided both data stay outside it ($e=2$; with $e=1$ it is $10n\le10n$); a coordinate plane gives
$6n>5n$ already with $e=1$.
\end{lemma}

\begin{proof}
At $G'=0$ the condition is $2>(A-3)/2$, i.e.\ $A\le6$. No projection is strict iff $f_{ij}=w_i+w_j-2\ge2$, i.e.\ $A-w_k\ge4$, for
every $k$. Summing over $k$ gives $2A\ge12$, so $A=6$ and $w_k\le2$ for all $k$, hence $w=(2,2,2)$. Conversely, for $w=(2,2,2)$ the
thresholds are $3/2$ at $G'=0$, $1$ at the axes and $1/2$ at the planes, and $f_{ij}=2$. Substituting in (\ref{eq:41}) gives the
stated inequalities.
\end{proof}

So in a strict $\kappa=1$ cell every column has weight two: $\Gm$ plus one period slot, or two period slots (as column $1$ of
Theorem~\ref{thm:T101}), and the line passes through a period vector $(P_1,P_2,P_3)$. A column of weight one gives a projection
with $f\le1$, which is a hyperplane statement. At the axes both data must stay outside every subgroup with that image; in
Theorem~\ref{thm:schema} this is the condition $\bigcap R_s=0$ there, and in the instances it is supplied by
Lemma~\ref{lem:inputs}(c) at $U=\C e_1$, and by (I) and Lemma~\ref{lem:inputs} at the other axes.

\begin{remark}[why the period datum is essential]\label{rem:generic}
Drop the datum $x_0=1$ in the proof of Theorem~\ref{thm:T94} and treat $(\Omega_1,\Omega_2,\Omega_3)$ as an arbitrary $\Qb$-independent
vector. Then the statement becomes a mixed strong six exponentials claim on $(\Gm^n\times E_1^{n/2})\times\Gm^n\times\Gm^n$ with
weight $4n$, $\kappa=0$, $\lambda=2n$, and (\ref{eq:41}) at $G'=0$ reads $2(2n+4n)=12n\le3\cdot4n$, an equality. Likewise, each datum
alone is consistent with the count ($14n\le15n$ at $G'=0$), each projection to $\C^2$ allows both data (with equality), deleting
$\kappa$ gives $16n\le18n$, and a non-CM $E_2$ gives $18n\le18n$.
\end{remark}

\begin{remark}[enumeration]\label{rem:enum}
\emph{[Numerical, exhaustive within a type model.]} The script \file{anc/u101\_enum.py} enumerates all lines
$V=\C(P_1,P_2,P_3)$ with pairwise distinct monomial periods $P_j$ (of $\Gm$ or of up to three CM curves with distinct CM
fields), two data whose column-$1$ entries are $\log\alpha$, $2\pi i$, $\beta\in\Qb^\times$ or an elliptic logarithm, and every
placement of the other entries in a $\Gm$, $\Ga$ or curve slot. It counts $\lambda$ on lifts, with relation spaces taken as
large as the known transcendence results allow. It finds $19\,645$ configurations of weight $A\le8$, of which $5\,274$ are
strict at every connected subgroup. After removing those implied by a single-number theorem, by one row alone, by (strong) six
exponentials, by Theorem~\ref{thm:T94p} or by a result of \cite{Note} on a projection, $634$ remain with no strict projection,
all of weights $(2,2,2)$, as Lemma~\ref{lem:kappa1} predicts; a further $305$ are implied by new strict projections to $\C^2$,
all with a $\Ga$ slot (Theorem~\ref{thm:T101a} is the cleanest).

\emph{Comparison with Theorem~\ref{thm:schema}} (the script \file{anc/schema\_ext\_vs\_u101.py}, run with \texttt{-{}-fast}, re-runs the enumeration and
reproduces the numbers above; \file{anc/schema\_ext\_fail\_list.py} lists the exceptions below). Exactly $4\,482$ of the
$19\,645$ configurations lie in the class of Theorem~\ref{thm:schema}: two slots of weight one in every column, at most one
$\Ga$ slot per column, each receiving at most one entry; the other $15\,163$ have a column of weight $\ne2$. We evaluate (\ref{eq:crit}) with the enumeration's relation spaces (its
adversarial model: every pattern of relations not excluded by a known transcendence result is allowed, slot by slot, and
two slots may share a relation unless that would make a provably transcendental period ratio algebraic; the criterion
must hold for every allowed pattern)
over all layouts whose components are the intersections of $U$ with coordinate spans, $U$ running over $306$ subspaces of
$\C^3$ spanned by vectors with entries in $\{-1,0,1,2\}$; taking each component maximal in $U$ suffices, as larger components
only increase $r$ and $w$. Among the $1\,670$ configurations of the class that the enumeration finds strict, the criterion
holds for $1\,582$. It also holds for $66$ configurations that the enumeration does not find strict; there the graph rule
kills a copy that the enumeration keeps alive, as for the fourth row of Remark~\ref{rem:more}.

All $634$ configurations above lie in the class, and the criterion holds for $622$ of them; the second diagonal rule is
needed for four of these. The other $12$ are trivially true: one datum has algebraic entries in two columns, so the ratio
of their periods ($\Omega_2/\pi$ or $\Omega_2/\Omega_3$) would be algebraic, contrary to Chudnovsky's and W\"ustholz's theorems
(the enumeration's sorting checks single entries only). On these $12$, and on the remaining $76$ strict configurations of
the class on which the criterion fails, the enumeration's verdict depends on its model, which takes vector subgroups to
be products of coordinate lines: a vector subgroup on a diagonal of $\Ga$ slots defeats the dead-slot bound there, and the
true count for it is not decided by the criterion. None of these $76$ is among the $634$.
\emph{[Numerical, exhaustive within the enumeration's type model.]}
\end{remark}

\section{Complex exponents and the conjugation boundary}\label{sec:complex}
This section concerns $2^\sigma,3^\sigma$ for non-real $\sigma$, as they arise from CM lattices ($2^\sigma,3^\sigma\in O_K$, $K$ imaginary
quadratic). Its content is folklore level: it combines the six exponentials theorem with complex conjugation, as in Diaz
\cite{Di04} and \cite[Cor.~2.7]{W07}. We include it because it marks where the methods of this paper cannot go.

Let $\Sigma=\{\sigma\in\C:2^\sigma,3^\sigma\in\Qb\}$, with $\log2,\log3$ real. $\Sigma$ is a $\Q$-vector space containing $\Q$ and stable under
complex conjugation; four exponentials for $(2,3)$ is $\Sigma=\Q$.

\begin{lemma}\label{lem:Sigma}
$\dim_\Q\Sigma\le2$, and exactly one of the following holds: $\Sigma=\Q$; $\Sigma=\Q+\Q t$ with $t\in\R\setminus\Q$; or $\Sigma=\Q+\Q iv$ with
$v\in\R^\times$.
\end{lemma}

\begin{proof}
If $1,\sigma,\sigma'\in\Sigma$ were $\Q$-independent, the six numbers $2^{1,\sigma,\sigma'}$, $3^{1,\sigma,\sigma'}$ would contradict the six
exponentials theorem. If $\Sigma=\Q+\Q\tau$ with $\tau\notin\R$, then $\bar\tau=a+b\tau$ with $a,b\in\Q$; imaginary parts give $b=-1$, real parts
$2\,\mathrm{Re}\,\tau=a$, so $\Sigma=\Q+\Q i\,\mathrm{Im}\,\tau$. Finally $\Q+\Q\tau$ with $\tau\notin\R$ meets $\R$ only in $\Q$, so the cases are
exclusive.
\end{proof}

\begin{corollary}\label{cor:excl}
Either four exponentials holds for $(2,3)$ at every real $t$, or there is no non-real $\sigma$ with $2^\sigma,3^\sigma\in\Qb$. In particular a
real counterexample (for example $2^t,3^t\in\Z$ with $t\notin\Z$) excludes every non-real one, and conversely.
\end{corollary}

Now let $K$ be imaginary quadratic and suppose $\sigma\notin\R$ with $\alpha_2=2^\sigma$, $\alpha_3=3^\sigma\in O_K$. By Lemma~\ref{lem:Sigma},
$\sigma=a+iv$ with $a\in\Q$; since $\alpha_2\bar\alpha_2=2^{2a}\in\Z$, $2a=k\in\Z_{\ge0}$, and likewise $\alpha_3\bar\alpha_3=3^k$. Put
$\zeta_p=\alpha_p/\bar\alpha_p=p^{2iv}$.

\begin{proposition}\label{prop:split}
If neither $2$ nor $3$ splits in $K$, there is no such $\sigma$. This holds for $K=\Q(\sqrt{-d})$ with $d\in\{1,3,19,43,67,163\}$. If
exactly one of $2,3$ splits ($d=2,7,11$ among class number one), or both split (e.g.\ $d=23,47$), we know no proof that there is
none.
\end{proposition}

\begin{proof}
Since $\alpha_p\in O_K$ and $(\alpha_p)(\bar\alpha_p)=(p)^k$, the ideal $(\alpha_p)$ is supported on the primes above $p$. If $p$ does not
split, the only prime of $O_K$ above $p$ is stable under conjugation, and $(\alpha_p)$ is a power of it, so $(\alpha_p)=(\bar\alpha_p)$ and
$\zeta_p$ is a unit of $O_K$, a root of unity. If this holds for $p=2,3$, then $v\log2$ and $v\log3$ lie in $\pi\Q$, and $v\ne0$ gives
$\log3/\log2\in\Q$, which is false. The splitting behaviour of $2$ and $3$ in the listed fields is checked in
\file{anc/check\_splitting.py}.
\end{proof}

\begin{remark}[out of reach]\label{rem:complexreach}
\emph{[Proof sketch.]} In the open cases the hypothesis gives two algebraic integers on the $\Gm$-side and nothing on an
elliptic or abelian factor: $\mathrm{End}(E)$ acts on $E$, not on $\Gm$. With $Y=\Z+\Z\sigma$ on $\Gm^2$ the subgroup count gives rank
$\ge1$, which is no information; when one prime does not split, the hypothesis puts a period $i\pi r$ in the matrix
$\bigl(\begin{smallmatrix}\log p&i\pi r\\ \log q&\mathrm{Log}\,\xi\end{smallmatrix}\bigr)$, i.e.\ four exponentials with one period entry
($q^{i\pi r/\log p}\notin\Qb$), and the period term does not help on a rank-one $\Gm^2$ configuration. The instances become
reachable only if $\sigma$ is tied to a CM period, which is the setting of \cite{Note}.
\end{remark}

\section{Controls, open cases and numerics}\label{sec:remarks}

\emph{Which hypotheses carry the proofs.} In Theorem~\ref{thm:T94}, deleting the period datum, replacing a curve by a non-CM
curve, keeping one datum, or projecting to two columns each turns the decisive inequality into a non-strict one
(Remark~\ref{rem:generic}). Lemma~\ref{lem:inputs}(c) is used: without $R_2\cap R_3=0$ the axis $U=\C e_1$ gives $10n\le10n$. Some
relaxations fail only for the method: for isogenous curves or torsion $u$ the statement is trivially true (\S\ref{sec:T94p}).

\emph{Open relaxations.} $u=0$ ($\alpha^t,\alpha^{t'}$ not both algebraic), $\lambda=0$ ($e^{tu},e^{t'u}$), $\Omega_3/\Omega_2\in\Q$ (outside four
exponentials), non-CM curves (predicted by four exponentials; the count is at equality), and in Theorem~\ref{thm:T101} a torsion
$u_2$. The general form ``$\dim_{\Qb}\{x:x\Omega_j\in\Qb+\Qb\Lg+\Qb\Lg_{E_j},\ j=1,2,3\}\le2$'' is not proved: for two data of pure $\Gm$ type
no curve slot is killed, and the subtorus case is not excluded. (The particular statement $\alpha^t,\alpha^{t'},\gamma^t,\gamma^{t'}$ for two
logarithms is the classical six exponentials theorem, since $1,t,t'$ are $\Q$-independent under the hypotheses of
Theorem~\ref{thm:T94}, by W\"ustholz.) Fibre slots, CM abelian surfaces and non-CM curves in the schema were not treated, nor were live-slot
rules beyond the two diagonal rules (which would be needed to decide the $76$ configurations noted at the end of
Remark~\ref{rem:enum}).

\emph{Linearisation.} \emph{[Heuristic.]} Under the hypothesis of Theorem~\ref{thm:T94} the matrix with rows
$(\Omega_1,\Omega_2,\Omega_3)$, $(\log\alpha,t\log\alpha,t'\log\alpha)$, $(u,tu,t'u)$ has rank one, so its $2\times2$ minors vanish. Each
minor is bilinear in periods of two different $1$-motives. The known quadratic period relations (Legendre, Masser's
$\eta=a\Omega+b\pi/\Omega$ for CM curves, the Riemann bilinear relations) all involve quasi-periods or $\pi$, and neither occurs; so
we see no way to reduce the hypothesis to linear relations among periods, which the analytic subgroup theorem would decide.
The same holds for the other instances. This is why we regard the statements as genuinely of four-exponentials type.

\emph{Numerics.} \emph{[Numerical.]} At two instances (the curves of Example~\ref{ex:T94}, and $y^2=x^3-36x$ with $(12,36)$,
$y^2=x^3-2$ with $(3,5)$, $y^2=x^3-35x-98$ with CM by $\Q(\sqrt{-7})$) the numbers of Theorems~\ref{thm:T94}, \ref{thm:T101},
\ref{thm:T101c} and~\ref{thm:T101a} were computed to $800$ and $1200$ digits with PARI/GP (\file{anc/u101\_numerics.gp},
\file{anc/ref\_numerics.gp}, with outputs); integer-relation searches for minimal polynomials of degree $\le8$ found none, at the
height level of a transcendental control.

\subsection*{Ancillary files}
The folder \file{anc/} holds the following files. Every script uses exact arithmetic (python \texttt{fractions},
python-flint \texttt{fmpz}/\texttt{fmpq}, or Arb balls) and is run from inside \file{anc/}; the requirements are Python~3.10 or
later with \texttt{python-flint} and \texttt{sympy}, and PARI/GP for the \texttt{.gp} files. Outputs are the files
\file{*\_out.log}, as produced.
\begin{itemize}
\item \file{u101\_enum.py}: the enumeration of Remark~\ref{rem:enum} (writes \file{u101\_enum\_out.txt} and
\file{u101\_cells.json}). It stops itself after 19 minutes (constant \texttt{LIMIT}); on a slow machine, raise it.
\item \file{schema\_vs\_u101.py}: exact linear algebra in $\Q^3$ and the list of the $306$ subspaces used below; it imports
\file{u101\_enum.py}.
\item \file{schema\_ext\_vs\_u101.py}: the criterion of Theorem~\ref{thm:schema} on every enumerated configuration in its
class. \texttt{python schema\_ext\_vs\_u101.py -{}-fast} gives the numbers of Remark~\ref{rem:enum}
(\file{schema\_ext\_fast\_out.log}, about 15 minutes).
\item \file{schema\_ext\_fail\_list.py}: the $12$ new configurations on which the criterion fails, each with the reason
(\file{schema\_ext\_fail\_list\_out.log}, about 10 minutes).
\item \file{check\_examples.py}, \file{check\_splitting.py}: $j$-invariants, non-torsion of the example points
(Nagell--Lutz), Arb values of $\varpi$ and $\Omega_\rho$, the count arithmetic, and the splitting of $2$ and $3$ in
$\Q(\sqrt{-d})$.
\item \file{u101\_numerics.gp}, \file{ref\_numerics.gp}: the numerics of \S\ref{sec:remarks}, run as
\[\texttt{gp -q -{}-default parisizemax=2000000000 u101\_numerics.gp > u101\_numerics\_out.log}\]
and likewise for \file{ref\_numerics.gp}.
\end{itemize}

\subsection*{Use of AI tools}
This work was carried out with substantial assistance from AI systems (Anthropic's Claude models), which were used to search
the literature, to develop and check the proofs, to run the computer enumeration and to draft this text. All review so far is
by AI referees; no human expert has checked the proofs. The author directed the project and is responsible for its content.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}